\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=15pt]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{gray}{0}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=inkblue,
            citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Finite determination of block blow-up ranks},
  pdfauthor={Kevin Cui},
  pdfsubject={Matrix spaces, integer semigroups and common adapted bases},
  pdfkeywords={matrix space, blow-up rank, semigroup, subspace arrangement, matroid intersection}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\A}{\mathcal A}

\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}

\newcommand{\Om}{\Omega}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\clip}[2]{[#1]_{#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\makeatletter
\renewcommand{\@settitle}{%
   \begin{center}\Large\bfseries\@title\par\end{center}}
\makeatother
\title[Finite determination of block blow-up ranks]{Finite determination of block blow-up ranks}
\author{Kevin Cui}
\thanks{ORCID \href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
Fix a rectangular array of matrix spaces. Repeat the row and column
types independently, choosing each block from its prescribed space.
We prove that the maximum ranks at bounded multiplicities determine
the maximum ranks at all multiplicities, with a bound depending only
on the block dimensions. Over every field, two arrays with \(2h+2\)
types of dimensions at most five can first disagree at multiplicity
\(4^h\), even with identical asymptotic ranks. The attainable
rank lower bounds form a finitely generated monoid with an explicit
bound on its generators. A dimension cut gives the leading term of
the rank. The exact correction depends only on the multiplicities
and the slacks of the cuts, all truncated at a uniform threshold.
The main step compresses an invertible matrix along a repeatable
invertible block by elimination in a finite-dimensional algebra.
We apply the result to common adapted bases. For any subspace
arrangement, the minimum codimension of an adapted restriction of
several copies is eventually linear with a computable periodic
remainder. We also give sharp bounds for subspaces and flags.
\end{abstract}
\maketitle

\section{Introduction}

Let \(\F\) be a field and let \(\LL_{ij}\) be a linear space of
\(e_i\)-by-\(d_j\) matrices over \(\F\) for each pair of indices
\(1\le i\le a\), \(1\le j\le b\). All \(d_j,e_i\) are positive.
We may repeat the \(i\)-th row type \(y_i\) times and the \(j\)-th
column type \(x_j\) times. Each of the \(y_i x_j\) resulting
blocks of type \((i,j)\) may be chosen independently in
\(\LL_{ij}\). How does the maximum rank depend on the numbers
of copies?

With scalar blocks this is a bipartite matching problem with vertex
capacities. A minimum cut gives the exact answer. With matrix blocks
the same dimension argument gives an upper bound, but equality can
fail. A single space of alternating matrices of order three has
maximum rank two and dimension bound three. Over small finite fields
even divisibility of the maximum rank by a common multiplicity can
fail \cite{DMsmall}. We show that the entire discrepancy, for all
choices of the multiplicities, is controlled by finite data.

\subsection{The rank function}
Put \(D_j=\F^{d_j}\), \(E_i=\F^{e_i}\), and write
\(z=(x,y)\in\N^{b+a}\). The space of allowed maps is
\[
 \LL(z)=\bigoplus_{i,j}\Mat_{y_i\times x_j}(\F)\otimes\LL_{ij}
       \ \subseteq\ \Hom\left(\bigoplus_j D_j^{x_j},
                              \bigoplus_i E_i^{y_i}\right).
\]
Powers on vector spaces here denote direct sums. Put
\[
 N(z)=\sum_j d_j x_j,\quad M(z)=\sum_i e_i y_i,\quad
 R(z)=\max_{B\in\LL(z)}\rank B,\qquad
 p=a+b,\quad s=\sum_j d_j+\sum_i e_i .
\]
Our first result concerns the additive monoid
\[
                \cR=\{(z,k):z\in\N^p,\ 0\le k\le R(z),\
                                       k\in\mathbb Z\}.
\]
Addition is realized by direct sum followed by permutations of
copies of each type. We record lower bounds on the rank. We do not
assume that every smaller rank occurs.

\begin{theorem}[Finite determination]\label{thm:finite}
There is an explicit integer \(G=G(s,p)\le(s+2)^{O(p^2)}\),
independent of the field and of the entries of the matrix spaces,
such that \(\cR\) is generated by its elements with
\(M(z)+N(z)-k\le G\).
Consequently the table of \(R(z)\) for \(0\le x_j,y_i\le G\)
determines \(R\) everywhere. Every such rank function over an
infinite field also occurs over a finite field and all its
extensions, with the same block dimensions.
\end{theorem}

The dependence on the number of types is substantial.
Theorem~\ref{thm:lower} constructs, over each field, two arrays
with \(2h+2\) types of dimensions at most five whose first
disagreement on a cube of multiplicities occurs at radius
\(4^h\). Even knowing the minimum cut function does not shorten
this test. A similar delay occurs for the first change of rank
under extension of a finite field, at the sharp local dimension
threshold in Proposition~\ref{prop:field}.

Here and throughout, explicit bounds are given to ensure finite
tests. They do not imply efficient preprocessing. Over a finite
field the bounded tests can simply enumerate the allowed matrices.
Over an infinite field they are polynomial identity tests.

\subsection{The exact correction to a cut}
For \(X_j\le D_j\), let \(Y_i(X)=\sum_j\LL_{ij}X_j\), using the
linear span of all images. Let \(\Lambda\) consist of the distinct
linear forms
\begin{equation}\label{eq:cuts}
       \lambda_X(z)=\sum_j (d_j-\dim X_j)x_j
                           +\sum_i(\dim Y_i(X))y_i
\end{equation}
and the form \(M(z)\). In the definition of \(\Lambda\) we use
subspaces over an algebraic closure, extending the matrix spaces
by scalars. Over a finite field one may instead use just the base
field. There are finitely many coefficient vectors in either case.
Write \(D(z)=\min_{\lambda\in\Lambda}\lambda(z)\).
Restriction to \(\bigoplus_j X_j^{x_j}\) gives \(R(z)\le D(z)\).
For \(u\ge0\) write \(\clip uK=\min(u,K)\), and apply this
notation to vectors componentwise.

\begin{theorem}[Truncated cut data]\label{thm:cuts}
There is an explicit \(K=K(s,p)\le(s+2)^{O(p^2)}\) such that
\begin{equation}\label{eq:correction}
 R(z)=D(z)-
   \Phi\left(\clip zK,\
     \bigl(\clip{\lambda(z)-D(z)}K\bigr)_{\lambda\in\Lambda}\right),
 \qquad 0\le\Phi\le\sum_j d_j^2 ,
\end{equation}
for a finite table \(\Phi\) depending on the matrix spaces.
Given the cut list, this table can be obtained from bounded
rank tests. Corollary~\ref{cor:fpt} also gives a valid list
of linear upper bounds from rank data alone.
Simultaneously for every \(z\) one has
\[
         R(nz)=nD(z)\quad\text{for all }n\ge B(s+2),
           \qquad B(t)=O(t^2\log(t+1)).
\]
\end{theorem}

In particular there are no congruence tests in \eqref{eq:correction}.
On an affine ray \(z=z_0+nv\) in the nonnegative orthant the rank
is exactly affine with slope \(D(v)\) once
\(n\ge K+M(z_0)+N(z_0)\). Indeed the cuts minimizing at \(v\)
then determine the minimum, and all other cut slacks are at
least \(K\). The truncated multiplicities have also stabilized.
Even when every multiplicity tends to infinity, a nonzero correction
can persist along a translated ray. We give an example in
Section~\ref{sec:example}.

\subsection{Adapted bases}
A basis of a vector space \(V\) is adapted to a family
\(\A=(U_i)_{i\in I}\) of subspaces if it contains a basis of each
\(U_i\). Let \(c_m(\A)\) be the least codimension of a subspace
\(H\le V\otimes\F^m\) on which the induced family
\((H\cap(U_i\otimes\F^m))_{i\in I}\) admits an adapted basis of
\(H\). A single restriction acts on all members and may mix
the copies.

\begin{theorem}\label{thm:adapt}
For every finite family in a finite-dimensional vector space,
the limit \(\gamma=\lim_m c_m(\A)/m\) is rational and is attained
at a finite multiplicity. The sequence \(c_m(\A)-m\gamma\)
is eventually periodic. There is a finite procedure for computing
the whole sequence, including a threshold and the least eventual
period. Both the slope and this period are invariant under extension
of the field.
\end{theorem}

The slope comes from a linear program on the intersections of the
original family. Finite multiplicities need more information. We
will see examples in which infinitely many values change after a
field extension even though the period does not.

\subsection{Context and method}

For a fixed matrix space, the relation between rank, common
blow-ups and shrunk subspaces is central to noncommutative
rank. Ivanyos, Qiao and Subrahmanyam proved the regularity
lemma for blow-ups over sufficiently large fields and gave
constructive rank algorithms \cite{IQS,IQS2}. Derksen and
Makam proved strong bounds on the size needed for a common
blow-up over infinite fields \cite[Theorem 1.8]{DMdegree}.
Restriction of scalars for small fields is used in
\cite[Corollary 1.7 and Section 5.2]{IQS2}. In our notation,
\(D(z)\) is the asymptotic rank of the single space \(\LL(z)\)
under common blow-up. An estimate in terms of the size of
\(\LL(z)\) can grow without bound as \(z\) varies. Our estimate
in Theorem~\ref{thm:cuts} works simultaneously for all \(z\).
Iwamasa's recent theorem \cite[Theorem 1.1]{Iwamasa} gives a
stronger estimate for symbolic blow-ups in terms of the ranks
of the coefficient matrices. Corollary~\ref{cor:I} combines
it with an interpolation argument to give a threshold of order
\(r\log(r+1)\) for actual evaluations, where \(r\) is the
largest local minimum dimension, taken to be at least one.
We include the elementary counting argument because it gives
a self-contained route to finite determination.

The qualitative finite-generation question has a second
interpretation. Put a basis of \(\LL_{ij}\) on the arrows from
\(j\) to \(i\) in a bipartite quiver. Over the complex numbers,
the feasible square sizes are the weights admitting a
semi-invariant nonzero at this representation, with the signs
fixed by the two sides. These weights form the orbit semigroup
studied by Chindri\c{s} \cite{Chindris}. For the determinantal
description see Chindri\c{s} and Kline \cite[Corollary 11]{CK}.
In this bipartite setting finite generation follows from that
of the semi-invariant ring. Indeed a nonzero evaluation of a
weight-homogeneous polynomial requires a nonzero evaluation of
at least one monomial in weight-homogeneous generators. All
generator weights have the prescribed signs, by scalar changes
of basis at the vertices. The degree bounds of Derksen and
Makam \cite[Corollary 1.4]{DMquiver} already give effective
bounds in characteristic zero. Their Proposition 1.5 shows
exponential growth for degrees defining a null cone.

Two issues remain for the questions here. First, over a finite
field the determinant may vanish at every point even when its
polynomial is nonzero. We require actual evaluations. Second,
finite generation generally allows congruence conditions near
a face of a cone. For example the monoid generated by \(2\)
alone tests parity arbitrarily far from zero. The proof of
\eqref{eq:correction} has to eliminate this possibility also
on translates of lower-dimensional faces. The lower bound in
Theorem~\ref{thm:lower} compares entire rank tables, including
rectangular and singular sizes, of two arrays with identical
asymptotic ranks.

We work first with square matrices. Section~\ref{sec:rays}
counts kernel vectors after grouping inputs by their spans in
the original types. Section~\ref{sec:compress} treats a different
question. Given a fixed exceptional part, how many copies of
an invertible part can be needed before the combined system is
invertible? We perform elimination over an algebra of maps
on the repeatable part and then linearize products using extra
copies. The latter step is related to Higman linearization
\cite[Theorem 2.7]{AJ}. Grouping the products is important
for a bound linear in the size of the exceptional part.
Section~\ref{sec:monoid} combines these arguments to preserve
small slacks and discard the others. Sections~\ref{sec:rank}
and~\ref{sec:transfer} pass to arbitrary ranks and ground fields.

Finally we use the result for simultaneous independence
constraints. Klyachko's Helly theorem tests the existence of a
common adapted basis on subfamilies of size at most one more
than the ambient dimension \cite[Theorem 6.1.2]{Klyachko}.
Jafari and Kaveh extend this to flats of a matroid \cite{JK}.
Here we keep the entire family and restrict the ambient space.
Section~\ref{sec:adapt} gives the exact sequence of optimal
codimensions. Section~\ref{sec:sharp} bounds this sequence
sharply in terms of the number of relations in a shortest
generating list for all intersections. We use the intersection
construction of Di Rocco, Jabbusch and Smith
\cite[Algorithm 3.2 and Remark 3.3]{DJS}. For \(b\ge3\)
subspaces and \(e\) relations the maximum is
\(\lceil(b-2)me/2\rceil\). For \(b\) flags it is
\(e\lceil(b-2)m/2\rceil\).

With one relation we obtain an exact reduction to linear
information dispersal in Section~\ref{sec:one}. The optimal
normalized storage in terms of fractional covering is classical
\cite{NR,BC,MR}. We determine the least eventual period and
compute the remainder for a fixed field, and give an example
in which the field changes the cost at infinitely many sizes.

\section{Inverting on an integral ray}\label{sec:rays}

We start over \(\F=\mathbb F_q\). We allow a new array of the
same kind at any later step, with \(p,s\) always referring to
the array under discussion. A vector \(z\) is \emph{balanced} if
\(N(z)=M(z)\). Call this common value \(|z|\). Define
\[
 \cS=\{z\in\N^p:z\text{ is balanced and }\LL(z)
                      \text{ contains an isomorphism}\}.
\]
The zero-dimensional isomorphism is allowed. Define the rational
polyhedral cone \(\cC\) of balanced nonnegative real vectors by
the additional inequalities
\begin{equation}\label{eq:hall}
            \sum_j x_j\dim X_j\le\sum_i y_i\dim Y_i(X)
                     \qquad(X_j\le D_j).
\end{equation}
Repeated coefficient vectors can be discarded. We use base-field
subspaces in this section. Clearly \(\cS\subseteq\cC\).

For a matrix space \(L\le\Hom(U,V)\) and \(T\le U\), put
\(LT=\spn\{Bt:B\in L,\ t\in T\}\). We say \(L\) has a
\emph{shrunk subspace} if \(\dim LT<\dim T\) for some \(T\).

\begin{lemma}\label{lem:noshrink}
For balanced integral \(z\), membership in \(\cC\) is equivalent
to the absence of a shrunk subspace for \(\LL(z)\).
This condition is unchanged on passing from a finite field to
its algebraic closure.
\end{lemma}

\begin{proof}
For \(T\le\bigoplus_j D_j^{x_j}\) let \(X_j\) be the sum of its
projections to the copies of \(D_j\). Since all blocks are chosen
independently, one at a time if desired,
\[
          \LL(z)T=\bigoplus_iY_i(X)^{y_i},\qquad
          \dim T\le\sum_j x_j\dim X_j .
\]
This proves one direction. Conversely take
\(T=\bigoplus_j X_j^{x_j}\), whose image lies in the indicated
sum even when some \(x_j\) vanish.

For the field assertion consider the function
\(f(T)=\dim T-\dim LT\) over the algebraic closure. It is supermodular
by \(L(T+T')=LT+LT'\) and \(L(T\cap T')\subseteq LT\cap LT'\).
Its maximizers are closed under sum and intersection. The largest
maximizer exists in finite dimension and is fixed by the
\(q\)-power Frobenius. Its unique reduced row echelon basis has
entries in \(\mathbb F_q\). Hence the maximum is unchanged.
\end{proof}

The following estimate is uniform in the whole vector of
multiplicities. Even if the square matrix at \(z\) is very large,
the bound uses only the dimensions of the original types. Put
\begin{equation}\label{eq:raybound}
  a_s=\lceil\log_2(2s+2)\rceil,\qquad
  B(s)=(2a_s+1)(s^2+1)+a_s(a_s-1).
\end{equation}

\begin{lemma}\label{lem:ray}
For every integral \(z\in\cC\), \(nz\in\cS\) for all
\(n\ge B(s)\). If \(q\ge 2s+2\), one may take
\(n\ge 1+\sum_j d_j^2\).
\end{lemma}

\begin{proof}
Discard types with zero multiplicity, keeping the original \(s\)
as an upper bound, and assume \(z\ne0\).
First work over an extension of size \(Q\ge2s+2\).
By Lemma~\ref{lem:noshrink} the inequalities \eqref{eq:hall}
continue to hold. If a nonzero tuple \(X=(X_j)\), other than
the full tuple, gives equality, use \(X_j,Y_i(X)\) as the
first blocks of bases at the corresponding types. All maps
are block upper triangular. Both diagonal arrays satisfy
\eqref{eq:hall} at the given multiplicities, by restriction
and passage to quotients. For the latter, lift a test tuple
to one containing \(X\) and subtract the equality for \(X\).
Iterate, discarding zero-dimensional summands. The sum of
the local dimensions over all diagonal factors is at most \(s\).
We obtain at most \(s\) nonzero square systems, each with
strict inequalities for every proper nonzero tuple.

Choose each allowed block at \(lz\) independently and uniformly
over the extension. In a fixed diagonal factor the projected
blocks are independent and uniform in their respective spaces.
For this factor denote the input dimensions by \(d'_j\),
and use \(X_j\) for the span of the \(lx_j\) entries of an input
vector of type \(j\). Write \(Y'_i(X)\) for the corresponding
sum of images in the factor. A fixed input with these spans is
killed with probability
\(Q^{-l\sum_i y_i\dim Y'_i(X)}\), since each output entry is
uniform in \(Y'_i(X)\) and different output entries are
independent. At most \(Q^{l\sum_j x_j\dim X_j}\) inputs have
the given spans. Their contribution to the expected number
of nonzero kernel vectors is at most one for the full tuple
and at most \(Q^{-l}\) for each proper nonzero tuple.

There are at most \(Q^{\sum_j(d'_j)^2}\) tuples of spans,
by listing \(d'_j\) spanning vectors at each type. Hence for
\(l\ge1+\sum_j d_j^2\) the probability of singularity in this
diagonal factor is at most
\[
                         \frac{1+Q^{-1}}{Q-1},
\]
since a nonzero kernel contains at least \(Q-1\) nonzero
vectors. The sum of these bounds over the factors is strictly
below one. No independence between different factors is needed.

Over the ground field replace every coefficient in an extension
of degree \(a\) by its matrix of multiplication on a ground-field
basis. Expanding in ground-field bases of the prescribed spaces
shows that, up to permutations, the resulting invertible matrix
is allowed at \(alz\). Use \(a=a_s\) and \(a_s+1\).
Every integer at least \(a_s(a_s-1)\) is a nonnegative combination
of \(a_s,a_s+1\), by division with remainder. Direct sums of
the witnesses from the two extensions now give the bound
\eqref{eq:raybound}.
\end{proof}

The lemma controls a ray through the origin. The key issue for
finite determination is to control a translate of such a ray,
including a translate which meets \(\cS\) for the first time
very far from the origin.

\section{Compression along an invertible block}\label{sec:compress}

In this section the field is arbitrary. For multiplicity vectors
\(z,z'\), denote by \(\LL(z,z')\) the allowed maps from the
column space at \(z'\) to the row space at \(z\). Thus
\(\LL(z,z)=\LL(z)\). The defining feature of our model is that
subdividing both lists of multiplicities into groups makes the
resulting rectangular blocks independent.

\begin{theorem}[Compression]\label{thm:compress}
Let \(v\in\cS\) have size \(d>0\), and let \(u\) be a balanced
nonnegative integer vector of size \(t\). If \(u+nv\in\cS\)
for some \(n\ge0\), then
\begin{equation}\label{eq:compression}
                 u+Nv\in\cS\qquad
                 \text{for every }N\ge 10d^5(d+t).
\end{equation}
\end{theorem}

There are two difficulties. An invertible matrix in the larger
space need not have an invertible block in any prescribed position.
Also, Gaussian elimination produces products that need not lie in
the original matrix spaces. We first allow those products and then
replace them by paths through extra copies of \(v\).

\subsection{Normalization and elimination}
Choose an isomorphism \(P\in\LL(v)\) and use it to identify the
column space of \(v\) with its row space \(W\).
The column and row spaces of \(u\) will be denoted by \(U,V\),
respectively. Thus \(\dim W=d\) and \(\dim U=\dim V=t\).
In this notation set
\[
 L=\LL(v,v)P^{-1},\quad X=\LL(v,u),\quad
 Y=\LL(u,v)P^{-1},\quad Z=\LL(u,u).
\]
In particular \(1_W\in L\). The allowed maps from \(W^n\oplus U\)
to \(W^n\oplus V\) have blocks of the form
\begin{equation}\label{eq:original}
        \begin{pmatrix}
          \Mat_n(L)& X^{n\times1}\\
          Y^{1\times n}& Z
        \end{pmatrix}.
\end{equation}
Here \(\Mat_n(L)\) means matrices with entries chosen in \(L\).
For spaces of maps we write a product for the span of compositions.
Let \(A\subseteq\End(W)\) be the unital algebra generated by
\(L\), and let \(a_0=\dim A\le d^2\). Enlarge the four spaces in
\eqref{eq:original} to
\begin{equation}\label{eq:enlarged}
                    A,\qquad AX,\qquad YA,\qquad Z+YAX .
\end{equation}
Multiplying the first \(n\) block columns by an invertible
matrix over \(A\), permuting the first \(n\) block rows, and
taking a Schur complement at an identity block in the upper
left preserve these four spaces. For example the correction
to the bottom right belongs to \((YA)(AX)\subseteq YAX\).

\begin{lemma}\label{lem:pivot}
If an invertible matrix with entries as in \eqref{eq:enlarged}
exists at \(n>\max(a_0,dt)\), one exists at \(n-1\).
\end{lemma}

\begin{proof}
Let \(B\in\Mat_n(A)\) be the upper left block of such a matrix.
The map from \(\ker B\) to the last row space \(V\) given by
the bottom left block is injective, so \(\dim_{\F}\ker B\le t\).
Consider the endomorphism of the \(\F\)-space \(A^n\) given
by left multiplication by \(B\). Its kernel is contained in
\(\Hom(W,\ker B)\), since a column of maps \(W\to W^n\) in that kernel
has image in \(\ker B\). Hence its image has codimension at most
\(dt\). At least one of the \(n\) coordinate projections of
this image onto \(A\) is surjective. Otherwise the image lies
in the product of \(n\) proper subspaces and has codimension
at least \(n\).

There is therefore a column \(b\in A^n\) with \((Bb)_i=1_W\)
for some \(i\). We show that \(b\) can be the first column of
an invertible matrix over \(A\). Since \(n>a_0\), a scalar
change of the \(n\) coordinates makes one entry of \(b\) zero.
The changed column still has a left inverse row over \(A\),
obtained from row \(i\) of \(B\) by the inverse change of
coordinates. Add to the zero entry the combination of the
other entries specified by that row. This elementary operation
creates \(1_W\). Permute it into the first position and clear
the remaining entries by left multiples of it. Reversing these
operations gives the required invertible matrix. This argument
does not require \(A\) to be a division algebra.

Make this change of block columns and move row \(i\) first.
The new upper left entry is \(1_W\). Its Schur complement is
invertible and belongs to the enlarged spaces at \(n-1\).
\end{proof}

\subsection{Returning to the prescribed spaces}
Every element of \(A\) is a linear combination of a fixed basis
of \(a_0\) words in \(L\) of lengths between one and \(a_0\).
Indeed, \(1_W\in L\), and the increasing chain of spans of
words stabilizes as soon as two consecutive terms agree.

\begin{lemma}\label{lem:paths}
An invertible matrix in the enlarged spaces at \(k\) can be
realized by an invertible matrix in the original spaces at
some size at most
\[
                  k+a_0(a_0+1)(3k+dt).
\]
\end{lemma}

\begin{proof}
A product along a path from an original column to an original
row, with \(l\ge1\) intermediate copies of \(W\), can be
added to a Schur complement at the cost of \(l\) new copies.
In detail, let the factors in order be \(B_0,\ldots,B_l\).
Place identities on the new diagonal, and \(-B_j\) in block
\((j+1,j)\) of the new lower bidiagonal matrix \(D\), for
\(1\le j<l\). Place \(B_0\) in the first new row from the
original input, and \(-B_l\) in the original output from the
last new column. The \((l,1)\) entry of \(D^{-1}\) is
\(B_{l-1}\cdots B_1\), with the empty product equal to the
identity. Thus the Schur complement contributes
\(B_l\cdots B_0\). Different paths use disjoint new copies.
A first step may act on several input columns, or a last step
may have several output rows, since all its entries can be
chosen independently. Terms of length one are inserted directly.

We count paths using the fixed word basis.
\begin{enumerate}
\item In the upper left, group the coefficients of a basis word
across all input columns of one output row. Use one path whose
first map has components equal to those scalar multiples of
the first letter. This takes at most \(ka_0\) paths.
\item In the upper right write each entry as a sum of basis words
times elements of \(X\). In the lower left use elements of \(Y\)
times basis words. These take at most \(2ka_0\) paths altogether.
\item In the bottom right keep the term from \(Z\) directly.
Fix a basis \(X_1,\ldots,X_l\) of \(X\), with \(l\le dt\).
Group each remaining product as \(Y_{ij}A_iX_j\), where
\(A_i\) is a word of the basis of \(A\) and \(Y_{ij}\in Y\).
This needs at most \(a_0dt\) paths.
\end{enumerate}
No path requires more than \(a_0+1\) intermediate copies.
The new diagonal part is invertible, and its Schur complement
is the prescribed invertible matrix. All entries used belong to
\eqref{eq:original}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compress}]
Start with a witness in the original spaces and allow the
enlargement \eqref{eq:enlarged}. By Lemma~\ref{lem:pivot}
we can reduce the number of copies to some
\(k\le\max(a_0,dt)\). Lemma~\ref{lem:paths} then returns a
witness in the original spaces, using at most
\[
  k+a_0(a_0+1)(3k+dt)\le 10d^5(d+t)
\]
copies. Additional copies of \(P\) give every larger size.
\end{proof}

\begin{example}\label{ex:linear}
Linear dependence on \(t\) in \eqref{eq:compression} is
necessary. Take \(W=\F\), \(U=V=\F^t\), \(L=\F\), both
off-diagonal spaces unrestricted and \(Z=0\). Invertibility
forces \(n\ge t\) by injectivity on \(U\). For \(n=t\) the
off-diagonal identity blocks give an isomorphism. These four
spaces are realized by two column and two row types, taking
one copy of the first pair for \(v\) and of the second for \(u\).
\end{example}

\section{Uniform bounds for the isomorphism monoid}\label{sec:monoid}

Return to \(\mathbb F_q\). We give explicit bounds for the
balanced problem before applying them to rank. All the integers
in the next display depend only on \(s,p\). Put
\begin{equation}\label{eq:G}
 H=s^p,\qquad L=pH B(s),\qquad
 T=(p+2)L(1+10L^6).
\end{equation}
We continue to write \(|z|\) for the common size of a balanced
vector.

\subsection{A bounded remainder}
The cone \(\cC\) is pointed since its coordinates are nonnegative.
Each of its nonzero extreme rays has a primitive integer generator
of size at most \(H\). In fact, take \(p-1\) independent equations
cutting out the ray from the balance equation, coordinate
hyperplanes and tight constraints in \eqref{eq:hall}. Their
coefficient rows have \(\ell^1\)-norm at most \(s\). The vector
of signed maximal minors has coordinates bounded by \(s^{p-1}\)
by Hadamard's inequality. Dividing by the common divisor and
multiplying the coordinate bound by \(\sum_j d_j\) proves the claim.

Any \(z\in\cC\) is a nonnegative combination of at most \(p\)
such generators. Indeed, intersect the cone with the hyperplane
of size one to obtain a bounded polytope, and eliminate linear
dependencies in a conical representation. Scale each chosen
generator by \(B(s)\) to obtain \(v_i\in\cS\), by
Lemma~\ref{lem:ray}. Taking integer parts of the new coefficients
gives, for integral \(z\),
\begin{equation}\label{eq:parts}
      z=u+\sum_{i\in J} n_i v_i,\qquad
      u\in\cC\cap\mathbb Z^p,\quad
      |u|\le L,\quad \sum_{i\in J}|v_i|\le L .
\end{equation}

Terms with \(n_i=0\) may be dropped. The zero cone requires no
rays.

\begin{remark}
Finite generation without a bound follows more easily. In each
of the finitely many forms \eqref{eq:parts} with fixed \(u\)
and fixed \(v_i\), the feasible coefficient vectors form an
upward closed set in \(\N^J\). Dickson's lemma gives finitely
many minimal vectors. This argument alone does not bound a first
feasible vector or decide that the set is empty. The translated
case of Theorem~\ref{thm:compress} supplies that information.
\end{remark}

\subsection{A conductor on each face}
We use a sufficient condition for membership away from the
boundary of each face. Let \(\mathcal I\) consist of the
coordinate forms and the right side minus the left side in
\eqref{eq:hall}. One may include the additional tests from an
algebraic closure, since the resulting rational cones agree
on rational points by Lemma~\ref{lem:noshrink}. Every form
\(f\in\mathcal I\) takes values in \([0,|z|]\) on \(\cC\).

\begin{lemma}\label{lem:conductor}
If \(z\in\cC\cap\mathbb Z^p\) and every positive \(f(z)\)
for \(f\in\mathcal I\) is at least
\[
                        C_0=pH B(s)(B(s)+1),
\]
then \(z\in\cS\).
\end{lemma}

\begin{proof}
Put \(b=B(s)\). Using the at most \(p\) primitive rays in
the representation above, subtract multiples
of \(b\) from each real coefficient, leaving a coefficient
in \([0,b)\). Thus \(z=bw+v\) for integral \(w,v\in\cC\),
with \(|v|\le pHb\). Whenever \(f(z)=0\) we have \(f(v)=0\).
Otherwise \(f(z)\ge C_0\ge(b+1)f(v)\). It follows that
\[
              z=b(w-v)+(b+1)v,\qquad w-v\in\cC .
\]
Both terms are in \(\cS\) by Lemma~\ref{lem:ray}.
\end{proof}

\subsection{Preserving a few small slacks}

\begin{lemma}\label{lem:small}
Let \(z\in\cS\) and let \(\mathcal J\subseteq\mathcal I\)
contain at most \(p\) forms, with \(f(z)\le h\) for all
\(f\in\mathcal J\), where \(h\ge0\) is integral. Then some
\(z_0\in\cS\) satisfies
\begin{equation}\label{eq:smallz}
             |z_0|\le T(h+1),\qquad
             f(z_0)=f(z)\quad(f\in\mathcal J).
\end{equation}
If \(z\ne0\), we can require \(z_0\ne0\).
\end{lemma}

\begin{proof}
Use \eqref{eq:parts}. Move into \(u\) every summand on which
some form in \(\mathcal J\) is positive. By integrality their
number, with multiplicities, is at most
\(\sum_{f\in\mathcal J}f(z)\le ph\). The new \(u\) has size
\(t\le L(1+ph)\). If no summands remain take \(z_0=z\).

Otherwise let \(v\) be the sum of one copy of each remaining
\(v_i\) and let \(n\) be the largest of their multiplicities.
Then \(v\in\cS\) and \(1\le|v|\le L\). Adding the missing copies
of each \(v_i\) to \(z\) gives \(u+nv\in\cS\). By
Theorem~\ref{thm:compress} we may take
\[
            z_0=u+10L^5(L+t)v\in\cS .
\]
The forms in \(\mathcal J\) vanish on \(v\), and
\(|z_0|\le t+10L^6(L+t)\le T(h+1)\).
At this stage \(z_0\) need not be coordinatewise bounded by \(z\).
\end{proof}

\subsection{Truncation and generation}

Starting from \(h_0=0\), form the integers
\begin{equation}\label{eq:threshold}
   h_{i+1}=T(h_i+1)+C_0\quad (0\le i\le p),\qquad
   K_0(s,p)=h_{p+1}+1 .
\end{equation}

\begin{proposition}\label{prop:slacks}
For integral \(z\in\cC\), membership in \(\cS\) is determined by
\(\bigl(\clip{f(z)}{K_0}\bigr)_{f\in\mathcal I}\).
A table deciding membership can be computed from the elements
of \(\cS\) of size at most \(K_0\). These elements generate
\(\cS\).
\end{proposition}

\begin{proof}
Let \(J_i=\{f\in\mathcal I:f(z)\le h_i\}\). Some consecutive
\(J_i,J_{i+1}\) have the same linear span, since there are
\(p+1\) transitions and the ambient dimension is \(p\).
Choose a basis \(\mathcal J\subseteq J_i\) of this span.
We claim that \(z\in\cS\) if and only if there exists
\(z_0\in\cS\) satisfying \eqref{eq:smallz} with \(h=h_i\).

Necessity follows from Lemma~\ref{lem:small}. Conversely,
all forms in the span of \(\mathcal J\) vanish on \(z-z_0\).
For every other form \(f\), the choice of \(i\) gives
\[
           f(z)>h_{i+1}\ge |z_0|+C_0\ge f(z_0)+C_0 .
\]
Thus \(z-z_0\in\cC\) and all its positive slacks are at
least \(C_0\). Lemma~\ref{lem:conductor} implies
\(z-z_0\in\cS\), proving the claim. The choice of \(i,\mathcal J\)
and the comparison with bounded \(z_0\) use only the truncated
data.

If \(z\in\cS\) and \(|z|>K_0\), take \(z_0\ne0\) as permitted
by Lemma~\ref{lem:small}. We have just proved that the remainder
\(z-z_0\) is feasible. Since \(0<|z_0|<K_0\), induction on size
proves the generation assertion.
\end{proof}

Equations \eqref{eq:raybound} and \eqref{eq:G} give
\(T,C_0\le(s+2)^{O(p)}\). Thus \eqref{eq:threshold} gives
\(K_0\le(s+2)^{O(p^2)}\). This bound does not use the number
of inequalities in the presentation of the cone.

\section{From isomorphisms to ranks}\label{sec:rank}

\subsection{Completing a rectangular matrix}
Given \(z=(x,y)\) and \(0\le k\le\min(N,M)\), with
\(N=N(z)\) and \(M=M(z)\), append a scalar column type with
multiplicity \(M-k\) and a scalar row type with multiplicity
\(N-k\). Allow all maps between an old and a new type, and only
the zero map between the new types. The enlarged space consists of
\begin{equation}\label{eq:padding}
           \begin{pmatrix}B&C\\ D'&0\end{pmatrix},
     \qquad B\in\LL(z),\quad C\in\Mat_{M\times(M-k)}(\F),
     \quad D'\in\Mat_{(N-k)\times N}(\F).
\end{equation}
It contains an isomorphism if and only if \(R(z)\ge k\).
Indeed the upper left block of an isomorphism is injective on
\(\ker D'\), of dimension at least \(k\). Conversely, choose
a \(k\)-space on which \(B\) is injective, use it as
\(\ker D'\) for a surjective \(D'\), and take \(C\) to
identify the new inputs with a complement to its image under
\(B\).

The map
\[
       (x,y,k)\longmapsto\bigl((x,M-k),(y,N-k)\bigr)
\]
is additive. Conversely balance of an enlarged size vector
forces the two formulas for \(k\) to agree. Invertibility
forces \(k\ge0\) by injectivity on the new inputs.
This gives a monoid isomorphism between \(\cR\) and the enlarged
isomorphism monoid. Its size is \(M+N-k\). Consequently
Theorem~\ref{thm:finite} over finite fields follows with
\[
                         G=K_0(s+2,p+2).
\]

The enlarged cone is also simple to describe. Take the subspace
on the new column type to be zero. If some \(X_j\ne0\), the
new row type receives its whole scalar space, giving slack
\(\lambda_X(z)-k\). If all \(X_j=0\), the inequality is trivial.
Now take the full new column type. When all \(X_j=0\), the slack
is \(k\). Otherwise it is \(\sum_j(d_j-\dim X_j)x_j\).
The new coordinate forms are \(M-k,N-k\). Thus the cone is
exactly
\begin{equation}\label{eq:rankcone}
          z\ge0,\qquad 0\le k\le D(z).
\end{equation}
In particular \(R(nz)=nD(z)\) for every
\(n\ge B(s+2)\), by Lemma~\ref{lem:ray}.

\subsection{An absolute deficiency bound}
Write \(D_0=\sum_j d_j^2\). Choose \(B\) uniformly in
\(\LL(z)\) over \(\mathbb F_q\). Group the inputs by the
subspaces \(X_j\) spanned by their entries of type \(j\).
For a fixed tuple of subspaces there are at most
\(q^{\sum_j x_j\dim X_j}\) such inputs. Each is killed with
probability \(q^{-\sum_i y_i\dim Y_i(X)}\). There are at most
\(q^{D_0}\) tuples of subspaces. Hence
\begin{equation}\label{eq:deficit}
    q^{N-R(z)}\le\mathbb E|\ker B|
           \le q^{D_0+N-D(z)},\qquad 0\le D(z)-R(z)\le D_0.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cuts} over finite fields]
Take \(K=K_0(s+2,p+2)+D_0+1\). Test \(k=D(z)-j\) in
increasing order of \(j=0,\ldots,D_0\), stopping at the first
feasible value. For each test, all the enlarged slacks just
listed, truncated at \(K_0(s+2,p+2)\), are determined by the
data in \eqref{eq:correction}. In fact \(\lambda_X(z)-k\)
is the given cut slack plus \(j\). The quantities \(M-k,N-k\)
arise from the two trivial cuts. A nonnegative integral linear
form evaluated up to \(K\) uses only the coordinates truncated
at \(K\). This gives \(D(z)\) up to \(K\), enough to recognize
\(k<0\) and to truncate \(k\) at the smaller threshold.
Proposition~\ref{prop:slacks} therefore performs each test
using only the stated data. Equation~\eqref{eq:deficit} guarantees
success. The index \(j\) of first success defines \(\Phi\).
\end{proof}

\section{Transfer and the role of the boundary}\label{sec:transfer}

\subsection{Infinite ground fields}
We spell out why the bounds above apply simultaneously to all
sizes over an infinite field, even in positive characteristic.
The ranks in the following lemma are ordinary maximum ranks.

\begin{lemma}\label{lem:model}
Fix a block array over an infinite field and a finite set of
multiplicities. There is an array over a finite field with
the same dimensions, the same ranks at all of these multiplicities,
and the same set of cut forms over the algebraic closure. The ranks at
these multiplicities persist over all extensions of the finite
field.
\end{lemma}

\begin{proof}
Choose bases of the matrix spaces. At a prescribed size put
independent variables on their coefficients in each block.
The maximum rank is the largest order of a minor which is
nonzero as a polynomial, since the field is infinite. For each
size keep one evaluation of such a minor with nonzero value.
The vanishing of larger minors is an identity of polynomials,
so persists under every specialization of the coefficients.
Also retain a nonvanishing minor certifying independence of
each chosen basis, when nonempty.

There are only finitely many possible dimension lists
\((\dim X_j,\dim Y_i(X))_{j,i}\).
Existence of each list over an algebraic closure is a finite
system of polynomial conditions. Use matrices whose columns
form bases of \(X_j\), and prescribe the ranks of these and the
concatenations of their images under all basis maps. A required
nonzero minor can be expressed by adjoining an inverse. More
generally a list of minors, at least one of which must be nonzero,
can be required to generate one by introducing coefficients for
a linear combination. For each realizable list keep a witness.
For every other list, Hilbert's Nullstellensatz gives an expression
of one in the ideal of the equations. Keep its coefficients too.

All this information lives in a finitely generated subring of the
algebraic closure, with the finitely many required nonzero values
inverted. Take a maximal ideal. Its residue field is finite.
Indeed, by Zariski's lemma a field of positive characteristic
finitely generated as a ring is a finite extension of its prime
field. In characteristic zero it would be a number field by
the same lemma over \(\mathbb Q\), integral over a localization
\(\mathbb Z[1/c]\) for one nonzero integer \(c\), by clearing
denominators in the monic equations of the ring generators.
This is impossible, since a subring over which a field is integral
must itself be a field. Indeed, a monic relation for the inverse
of any nonzero element puts the inverse back in the subring. The residue map preserves the retained
identities and witnesses, proving the lemma.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:finite}
and~\ref{thm:cuts}]
Let \(G=K_0(s+2,p+2)\). For each point \((z,k)\) of the rank
monoid of an infinite-field array, apply Lemma~\ref{lem:model}
to \(z\) and to the entire box of multiplicities at most \(G\).
In this finite-field model decompose \((z,k)\) into bounded
generators. Every summand also belongs to the original monoid,
since its multiplicities lie in the box. This proves the generator
bound over the infinite field.

Now apply Lemma~\ref{lem:model} just to the box. The two rank
monoids are generated by exactly the same bounded points, so
this single finite-field model agrees at every size. The same
argument applies to every finite extension of that model.
Any witness in its algebraic closure uses only a finite extension,
and any further extension leaves polynomial identities unchanged.
Thus the same agreement holds over every extension. The cut
lists over algebraic closures also agree. Thus the truncated
formula and the assertion about integral rays follow from
the finite-field case.
\end{proof}

\begin{corollary}\label{cor:modp}
Suppose each \(\LL_{ij}\) is specified by a list of integer
matrices. Outside a finite, effectively computable set of primes,
reduction modulo a prime preserves the ranks over \(\mathbb Q\)
at every multiplicity simultaneously.
\end{corollary}

\begin{proof}
For each size in the bounded box choose an integral evaluation
at which a maximal minor is nonzero, possible because the
integers are infinite. Omit the prime divisors of these finitely
many nonzero integers. All larger minors vanish identically
with integer coefficients and hence vanish after reduction.
Now apply Theorem~\ref{thm:finite}.
\end{proof}

\subsection{A translated ray can retain the entire discrepancy}
\label{sec:example}

It is tempting to expect the equality \(R=D\) once every
multiplicity is large. In fact every instance can be retained
at arbitrarily large multiplicities in a related array.

\begin{proposition}\label{prop:embedding}
For any array \(\LL\) there is an array \(\widehat\LL\) such
that for every \(z=(x,y)\) and \(n\ge0\) one has
\begin{equation}\label{eq:embedding}
     \widehat R(z_n)=ns+R(z),\qquad
     \widehat D(z_n)=ns+D(z),
\end{equation}
where every component of \(z_n\) is at least \(n\) and
\(z_n=z_0+n{\bf 1}\).
\end{proposition}

\begin{proof}
Use \(E_1,\ldots,E_a,D_1,\ldots,D_b\) as types on both sides.
Allow scalar multiples of the identity in each diagonal position,
the given array in the upper right, and zeros elsewhere. Use
column multiplicities \(n\) on \(E_i\) and \(n+x_j\) on \(D_j\),
and row multiplicities \(n+y_i\) on \(E_i\) and \(n\) on \(D_j\).

Scalar row and column operations among copies of one type put
each diagonal block into rank normal form. Such changes preserve
the space of allowed upper right blocks. Write the ranks of
the scalar matrices on the two diagonals as \(n-a_i'\) and
\(n-b_j'\), respectively. Eliminating the resulting identity
blocks leaves the upper right array with row multiplicities
\(y_i+a_i'\) and column multiplicities \(x_j+b_j'\), together
with zero rows or columns. Deleting the extra rows and columns
bounds the rank of this residual array by
\[
                   R(z)+\sum_i e_i a_i'+\sum_j d_j b_j'.
\]
Adding back the identity ranks gives \(ns+R(z)\) as an upper
bound, attained with full scalar ranks. Applying this identity
to multiples of all the sizes, including \(n\), and dividing
by the multiplier proves the second equality by
Theorem~\ref{thm:cuts}.
\end{proof}

For a small example use the single space
\[
       L=\{\operatorname{diag}(x,y,x+y): x,y\in\mathbb F_2\}.
\]
Its ordinary rank is two. Its cut bound is three, since after
extending the field there is an invertible member. The resulting
two-by-two array has rank \(6n+2\) and cut bound \(6n+3\)
at column multiplicities \((n,n+1)\) and row multiplicities
\((n+1,n)\). On the ray with all four multiplicities \(n\)
the diagonal alone gives rank \(6n\).

\subsection{How late can two rank functions first disagree?}
\label{sec:lower}

The next construction shows that even the radius of a determining
box, as opposed to the size of a generating set, can grow
exponentially. It works over every field.

\begin{theorem}\label{thm:lower}
For \(h\ge1\) and \(r\ge2\) there are two arrays on the same
\(h+1\) row and \(h+1\) column types, of dimensions at most
\(r+3\), with identical minimum cut functions. Their ranks
differ by exactly one when
\begin{equation}\label{eq:chain}
 x_0=y_0=1,\qquad x_i\ge r y_{i-1},\quad
                     y_i\ge r x_i\qquad(1\le i\le h)
\end{equation}
and agree at every other multiplicity. In particular the first
cube on which they differ has radius \(r^{2h}\).
\end{theorem}

\begin{proof}
We first give the small space on which the construction rests.
Write \(L\) for the alternating matrices of order three, with
zero diagonal also in characteristic two. Its \(y\)-by-\(x\)
block array has rank \(3\min(x,y)\) except at \(x=y=1\),
where the rank is two. For \(\min(x,y)=1<\max(x,y)\) use two
matrices with different kernel lines and transpose if needed.
For square multiplicity \(l\ge2\), permuting coordinates gives
the allowed matrix
\[
             \begin{pmatrix}
                0&I&A\\ -I&0&B\\ -A&-B&0
             \end{pmatrix}
\]
with \(l\)-by-\(l\) entries. It is invertible if \(AB-BA\)
is invertible, by elimination. For \(l=2\) take
\(A=E_{12}, B=E_{21}\), and for \(l=3\) take
\(A=E_{12}+E_{23}, B=E_{31}+E_{23}\), where \(E_{ij}\)
are matrix units. The commutators are respectively
\(E_{11}-E_{22}\) and \(E_{21}-E_{32}+E_{13}\).
Direct sums and adjoining zero rows or columns give all remaining
cases.

For the two arrays use the following summands, with the number
and type of their copies fixed by the subscripts.
\[
\begin{array}{c|cc}
 &\text{column summands}&\text{row summands}\\ \hline
 0 & C=\F^3 & R=\F^3,\ P_0=\F^r \\
 1\le i<h & A_i=\F,\ B_i=\F^r & S_i=\F,\ P_i=\F^r\\
 h & A_h=\F,\ B_h=\F^r & S_h=\F
\end{array}
\]
Allow all maps, independently, in the following positions for
\(1\le i\le h\),
\[
           A_i\to P_{i-1},\qquad C\to P_{i-1},\qquad
           B_i\to S_i,\qquad B_i\to R .
\]
On \(C\to R\) allow all maps in the first array and \(L\)
in the second. All unspecified positions are zero.

The blocks from \(A_i\) to \(P_{i-1}\) may be taken of full
rectangular rank at an optimum. The columns of this group have
no other entries, so their span in the indicated rows can always
be enlarged to the maximum dimension without losing rank.
The same argument with rows applies to \(B_i\to S_i\).
Eliminate those blocks. Besides their common rank contribution
the two problems now have the form
\[
       \begin{pmatrix}T&U\\ V&0\end{pmatrix},
       \qquad
       a=\sum_{i=1}^h(ry_{i-1}-x_i)_+,\quad
       b=\sum_{i=1}^h(rx_i-y_i)_+ ,
\]
where \(T\) is the indicated \(3y_0\)-by-\(3x_0\) central
matrix, \(V\) has \(a\) free rows and \(U\) has \(b\) free
columns. Here \(w_+=\max(w,0)\). The largest rank after choosing
\(U,V\) is nondecreasing in \(\rank T\). More explicitly, with
\(c=3x_0,\ d=3y_0\) and \(\rho=\rank T\), it is
\[
                 \min(c+b,d+a,c+d,\rho+a+b).
\]
Indeed, the row span of \(\binom TV\) can have dimension
\(\min(c,\rho+a)\), with the last \(a\) rows of rank
\(\min(c,a)\). Then the first \(d\) coordinate directions in
the target add \(\smash{d+\min(c,a)-\min(c,\rho+a)}\)
dimensions modulo its column space. Use as many as possible
of these directions in \(U\).

Consequently a difference can occur only for \(x_0=y_0=1\).
Substituting \(\rho=3,2\) gives a difference precisely for
\(a=b=0\), as asserted. Doubling any multiplicity vector
eliminates the difference, so the two cut functions agree by
Theorem~\ref{thm:cuts} applied along each ray. Finally
\eqref{eq:chain} forces \(y_h\ge r^{2h}\) and equality in every
inequality gives a witness in the cube of that radius.
\end{proof}

\subsection{A sharp threshold for field extension}\label{sec:threshold}
Define
\[
          \Delta=\max_{\LL_{ij}\ne0}\min(d_j,e_i)
\]
with maximum zero for an empty set.

\begin{proposition}\label{prop:field}
If \(q\ge\Delta\), extension of \(\mathbb F_q\) preserves
all ranks of the array, simultaneously at every multiplicity.
For every prime power \(q\) and every \(h\ge1\) there is an
array with \(\Delta=q+1\) and \(2h+2\) types whose ranks over
\(\mathbb F_q\) and over any proper extension first differ
at cube radius \(4^h\).
\end{proposition}

\begin{proof}
Put independent variables on a basis of each individual block.
In any minor polynomial, the sum of the exponents in all blocks
of one row copy is the number of its selected rows. The analogous
assertion holds at a column copy. On \(\mathbb F_q\), reduce
each positive exponent to its representative in
\(\{1,\ldots,q-1\}\) modulo \(q-1\), fixing exponent zero.
We claim that distinct monomials in this minor stay distinct
under reduction.

Otherwise choose a variable on which their exponents differ.
At its row copy there must be another variable with opposite
difference, since the total degree there is fixed. Both exponents
at each differing variable are positive, and the larger is at
least \(q\). Hence the row copy contributes at least \(q+1\)
rows. Applying the same reasoning at the column copy gives
at least \(q+1\) columns there. The chosen variable thus occurs
in a nonzero block with both dimensions greater than \(q\),
a contradiction. The reduced polynomial represents the same
function and has individual degrees less than \(q\). By univariate
interpolation in succession it is nonzero somewhere if the
original minor was nonzero. This proves the extension assertion.

For sharpness use Theorem~\ref{thm:lower} with \(r=2\),
changing both central dimensions to \(q+1\) and taking as
central space
\[
      L_q=\{\operatorname{diag}((u-\lambda v)_{\lambda\in\mathbb F_q},v)
                                      : u,v\in\mathbb F_q\}.
\]
Its scalar maximum rank is \(q\), and becomes \(q+1\) on
any proper extension. If \(l=\max(x,y)>1\), use multiplication
by \(\alpha,1\) on \(\mathbb F_{q^l}\), with
\(\alpha\notin\mathbb F_q\), for the coefficient matrices of
\(u,v\). All \(q+1\) diagonal maps are invertible. Restrict
their domains or project their ranges to get full rectangular
ranks. The calculation with the free rows and columns in
Theorem~\ref{thm:lower} now gives exactly the exceptional
set \eqref{eq:chain}. The largest local minimum is \(q+1\).
\end{proof}

\begin{corollary}[Common blow-ups from local dimensions]\label{cor:I}
Put \(r=\max(1,\Delta)\). Over an infinite field or a finite
field with \(q\ge r\), one has \(R(nz)=nD(z)\) for all \(z\)
and all \(n\ge r\). For \(q<r\), put
\(a=\lceil\log_q r\rceil\). The same assertion holds for
\[
                         n\ge (2a+1)r+a(a-1).
\]
\end{corollary}

\begin{proof}
For fixed \(z\) each member of a blockwise basis of \(\LL(z)\)
is supported on a single block, and hence has rank at most \(r\).
By Iwamasa's theorem \cite[Theorem 1.1]{Iwamasa}, every
symbolic blow-up of size \(n\ge r\) has normalized rank equal
to the supremum of the normalized symbolic ranks. This supremum
is \(D(z)\), by the cut bound and Theorem~\ref{thm:cuts}.
For an infinite field this gives the assertion directly. For
\(q\ge r\) use Proposition~\ref{prop:field} at \(nz\).
Otherwise use the result over extensions of degrees \(a,a+1\),
restrict scalars, and take direct sums as in Lemma~\ref{lem:ray}.
\end{proof}

\subsection{Computing the table from rank data alone}
Neither a search through subspaces of a large field nor the
construction of a finite model is necessary. The following
observation gives one algorithm for all fields.

\begin{corollary}\label{cor:fpt}
Knowing the bounded rank table of Theorem~\ref{thm:finite}
suffices to compute a cut list and the associated finite
correction table. For fixed \(s\), the maximum rank at binary
encoded multiplicities can be computed in deterministic time
polynomial in the input length over an explicitly presented
finite field or over the rationals. The degree of this polynomial
is absolute, with a prefactor depending only on \(s\).
\end{corollary}

\begin{proof}
Take all integral linear forms with column coefficients between
zero and \(d_j\), and row coefficients between zero and \(e_i\),
that satisfy \(\lambda(z)\ge k\) on every bounded generator.
These include all cuts and are valid on the entire monoid.
Taking large multiples shows that every retained form dominates
\(D\). Thus their minimum is \(D\).

The inequalities \(z\ge0,\ k\ge0,\ \lambda(z)-k\ge0\) for this
list describe the same cone in \eqref{eq:rankcone}. On the
enlarged balanced space each slack is integral on the lattice
and is at most \(M+N-k\) on the cone. The proof of
Proposition~\ref{prop:slacks} uses only these properties, a
description of the cone, and the ray estimates for that cone.
Indeed Lemmas~\ref{lem:conductor} and~\ref{lem:small} apply
unchanged with the new forms. Over an infinite field use the
common finite model from Theorem~\ref{thm:finite}. This computes
the correction on all realizable truncated data. Entries that
are not realizable may be set arbitrarily in the allowed range.

For the bounded tests, reduce the input lists to bases. In each
minor a coefficient variable appears in a single block, so its
individual degree is at most \(s\). If the field contains at
least \(s+1\) elements, a grid of \(s+1\) distinct values in each
variable detects every nonzero minor polynomial. This follows
by univariate interpolation in succession. Otherwise enumerate
the whole field in each variable. The number of grid points in
the preprocessing depends only on \(s\). Over the rationals use
integer grid points \(0,\ldots,s\). Rational elimination and
determinants in bounded dimension have polynomial bit complexity,
as do field operations in a finite field given in a polynomial
basis over its prime field. After preprocessing, evaluation uses
only linear forms, comparisons and a table lookup.
\end{proof}

\subsection{Path matrices of a quiver}
Let \(Q\) be a finite acyclic quiver with a representation \(W\)
having positive vertex dimensions. Fix disjoint sets of source
and target vertices. They need not be sources or sinks of the
quiver. For each selected pair take the span of the maps
\(W(p)\) along directed paths between them. A nonnegative
multiplicity at each selected vertex now defines exactly the
block array above. In particular the square path matrices
which can be made nonsingular over the ground field have a
uniformly bounded generating set in each fixed sign pattern.
Over \(\mathbb C\), by the determinantal description of the orbit
semigroup \cite[Corollary 11]{CK}, this tests all weights with the
chosen signs. Over finite fields the assertion concerns actual
choices of path coefficients. A nonzero polynomial in these
coefficients may vanish at every ground-field point.

\section{Common adapted bases for arbitrary arrangements}
\label{sec:adapt}

Let \(\A=(U_i)_{i\in I}\) be any finite family in \(V\), where
\(d=\dim V>0\). The zero-dimensional case is immediate. Set
\(U_T=\bigcap_{i\in T}U_i\) for \(T\subseteq I\), with
\(U_\varnothing=V\). Adjoin a new index \(0\) with \(U_0=0\).
For \(i\in I\cup\{0\}\) write
\[
       \mathcal T_i=\{T\subseteq I:i\notin T\},\qquad
       \pi_i:V\longrightarrow V/U_i .
\]
In particular \(\mathcal T_0=2^I\). Introduce the rational
polytope \(\mathcal P\) with coordinates \(u_T\ge0\) by
\begin{equation}\label{eq:rado}
        \sum_{T\in J}u_T
          \le \dim\sum_{T\in J}\pi_i U_T
        \qquad (i\in I\cup\{0\},\ J\subseteq\mathcal T_i).
\end{equation}
Let \(\sigma=\max_{u\in\mathcal P}\sum_T u_T\), and write
\(\gamma=d-\sigma\).

\begin{proposition}\label{prop:slope}
For every \(m\) one has \(c_m\ge m\gamma\).
If \(\F\) is infinite or \(|\F|\ge |I|-1\), then
\[
        md-c_m=\max\left\{\sum_T k_T:
                         k\in m\mathcal P\cap\mathbb Z^{2^{|I|}}\right\}.
\]
When \(|\F|\ge |I|\), every integral count vector in
\(m\mathcal P\) is realizable with its prescribed labels.
Over any field, if \(h\mathcal P\) contains an integral vector
of sum \(h\sigma\), then \(c_{nh}=nh\gamma\) for all sufficiently
large \(n\).
\end{proposition}

\begin{proof}
Assign a vector of an adapted basis its set \(T\) of memberships.
It lies in \(U_T\otimes\F^m\). For every \(i\) the images modulo
\(U_i\otimes\F^m\) of the basis vectors with \(i\notin T\)
are independent. Conversely, suppose one has a list of vectors
with assigned labels \(T\), each in \(U_T\otimes\F^m\), satisfying
all these independence tests. The test for \(i=0\) gives
independence of the entire list. In its span a linear combination
belongs to \(U_i\otimes\F^m\) only if the coefficients with
\(i\notin T\) vanish. Thus the list is an adapted basis there.
The type counts \(k_T\) necessarily lie in \(m\mathcal P\).

Take integral counts in \(m\mathcal P\).
For each \(i\) separately, Rado's independent transversal theorem
\cite{Rado} gives vectors meeting the independence test. Apply it
to \(k_T\) copies of the image of \(U_T\otimes\F^m\) for every
\(T\in\mathcal T_i\), using a basis of each image as the set of
choices. For a sublist of these copies it suffices to check
\eqref{eq:rado} on the types present, because the right hand
side is unchanged by repetitions. Lift the chosen representatives
to their prescribed spaces.

Assume \(I\ne\varnothing\), since the empty family is immediate.
It suffices to satisfy the tests for \(i\in I\) and to keep the
vectors labelled \(I\) independent. Indeed any relation among
all the vectors, projected modulo \(U_i\otimes\F^m\), has zero
coefficients on the labels omitting \(i\). Only the label
\(I\) remains after all tests. Choose those vectors first, using
the bound at \(i=0\).

Choose the remaining nonempty labels one position at a time,
maintaining the existence of a completion for each \(i\in I\)
separately. For a given test requiring the current position,
fix an available completion. Avoiding the span of the other
images in that completion excludes only a proper subspace of
the allowed choices. There are at most \(|I|-1\) such tests.
Over an infinite field one can avoid this union. Over a
field of size \(q\), even \(q\) proper subspaces cannot cover
a nonzero space, since each contains at most a \(1/q\) fraction
and they all contain zero.

For the positions labelled \(\varnothing\), let \(W\) be
the span of the vectors chosen so far. In each test \(i\in I\),
the forbidden subspace is
\(B_i=W+(U_i\otimes\F^m)\). Indeed the chosen vectors with
labels containing \(i\) have zero image in the quotient.
Its codimension is at least the number of remaining positions,
by the separate completions. Each choice outside the union
decreases all these codimensions by one. Thus one can finish
with the exact prescribed labels if \(|\F|\ge |I|\).

Suppose \(q=|I|-1\). While at least two positions remain,
the fraction covered is at most \((q+1)/q^2<1\).
Only the last choice can pose a problem. If the union covers
the space, some vector belongs to exactly one \(B_i\), since
the average number of memberships is at most
\((q+1)/q<2\). Subtract an element of \(W\) to move this
vector into \(U_i\otimes\F^m\). It still avoids every other
\(B_j\), so we can assign it the label \(\{i\}\) and satisfy
all tests. The total number of vectors has not changed.

The ranks in \eqref{eq:rado} do not change under extension
of scalars. In the remaining finite-field case pass to an
extension of degree \(n\) large enough for the construction at
multiplicity \(h\). Restrict scalars, replacing each vector
by its multiples by the members of a ground-field basis of the
extension. Every required independence is preserved. This gives
the last assertion and the rational minimum slope, since
\(\mathcal P\) has an optimal rational vertex.
\end{proof}

The bound \(q\ge |I|\) is sharp for realizing
\emph{prescribed counts}. Take all \(q+1\) lines of \(\mathbb F_q^2\),
\(m=1\) and just one vector labelled \(\varnothing\). The counts
satisfy \eqref{eq:rado}, but every vector belongs to some line.
If the label may vary, one can keep a vector on a line.

\subsection{The finite-field remainder}
We reduce the simultaneous tests to one rank table. Omit types
with \(U_T=0\), which have count zero. Put
\[
 D_T=\F^{(I\cup\{0\})\setminus T},\qquad
 E=\bigoplus_{i\in I\cup\{0\}} V/U_i .
\]
For each \(v\in U_T\), let \(L_T(v):D_T\to E\) send the basis
vector indexed by \(i\notin T\) to \(\pi_i v\) in summand \(i\).
Take one row type \(E\), with multiplicity \(m\), and one column
type \(D_T\) for each remaining \(T\), with multiplicity \(k_T\).
The prescribed space for type \(T\) is
\(\{L_T(v):v\in U_T\}\). A column of \(m\) such blocks is a single
choice of a vector in \(U_T\otimes\F^m\). Regrouping columns by
the basis indices \(i\) yields a direct sum of the independence
tests, with precisely the required sharing of the chosen vectors.
Consequently \(k\) is realizable if and only if the maximum rank
is \(\sum_T k_T\dim D_T\).

This is an equality in the upper bound by the total column
dimension. In any decomposition of a rank-monoid point attaining
it, each summand must attain the same bound. By
Theorem~\ref{thm:finite}, the pairs
\[
      (m,\ell)=\left(m,md-\sum_T k_T\right)
\]
for all realizable choices, including the zero pair, therefore
form a finitely generated monoid. Its nonzero generators
\((m_j,\ell_j)\) can be extracted from the bounded table,
and all have \(m_j>0\). Include \((1,d)\), the restriction to
the zero space. At a given \(m\), \(c_m\) is the minimum
possible \(\ell\).

\begin{proof}[Proof of Theorem~\ref{thm:adapt}]
Proposition~\ref{prop:slope} shows that the minimum generator
slope \(\min_j\ell_j/m_j\) equals \(\gamma\).
Let \(g\) be the gcd of the \(m_j\) with \(\ell_j=m_j\gamma\)
and put \(L=\max_j m_j\). For each residue \(r\) modulo \(g\)
take the shortest path distance \(\epsilon_r\) from zero to \(r\)
in the directed graph on \(\mathbb Z/g\mathbb Z\) having a step
of size \(m_j\) and weight \(\ell_j-m_j\gamma\) at every vertex.
All weights are nonnegative and the step of size one ensures
reachability. Removing cycles shows that the distance is attained
by a combination of total multiplicity at most \((g-1)L\).
Every realization of multiplicity \(m\) gives such a path to
its residue.

Every multiple of \(g\) at least \(L^2\) is a sum of optimal
generator lengths. Indeed, divide those lengths by \(g\) and
take residues modulo their minimum \(a\). They generate all
residues by the gcd condition. A simple path uses at most
\(a-1\) steps, each of size at most \(L/g\). Add copies of
\(a\) to obtain every sufficiently large integer, with the
claimed bound after rescaling. We have proved
\begin{equation}\label{eq:adapt-period}
        c_m=m\gamma+\epsilon_{m\bmod g}
                      \quad\text{for }m\ge2L^2 .
\end{equation}
Earlier values follow by finite minimization with the generators.
Only the zero residue has distance zero, since zero-weight
steps have lengths divisible by \(g\). The least eventual period
is therefore \(g\).

Finally \(g\) is the gcd of all \(m\) at which \(c_m=m\gamma\).
Each such \(m\) admits an integral optimum in \(m\mathcal P\).
Conversely, for any \(h\) with an integral optimum in
\(h\mathcal P\), all sufficiently large multiples of \(h\)
give equality by Proposition~\ref{prop:slope}. Consecutive
multiples show that \(g\mid h\). Thus \(g\) equals the gcd of
the multiplicities with an integral optimum in the polytope.
This description and the slope depend only on the dimensions
in \eqref{eq:rado} and are invariant under field extension.
\end{proof}

\section{Sharp bounds for subspaces and flags}\label{sec:sharp}

How large can the optimum in Theorem~\ref{thm:adapt} be?
We measure the failure of a common basis using the smallest
coordinate presentation that preserves all intersections.
Let \(g(\A)\) be the minimum length of a list of vectors in
\(V\) such that every \(U_T\), including \(V\), is spanned by
a sublist. The \emph{defect}
\[
                     \eta(\A)=g(\A)-\dim V
\]
vanishes exactly when there is an adapted basis. Write
\(c(\A)=c_1(\A)\) and \(\A^{[m]}=(U_i\otimes\F^m)_{i\in I}\).
A flag is a finite chain of subspaces. For a family of flags use
all of their members in the definitions of \(c_m\) and \(\eta\).

\begin{theorem}\label{thm:main}
Fix a field \(\F\) and integers \(b\ge3\), \(e\ge0\), and \(m\ge1\).
Let \(\mathfrak S_b(e)\) and \(\mathfrak F_b(e)\) denote the
families of \(b\) subspaces and \(b\) flags, respectively, of
defect \(e\) in arbitrary finite dimensions over \(\F\). Then
\begin{align}
 \max_{\A\in\mathfrak S_b(e)} c_m(\A)
    &=\ceil{\frac{(b-2)me}{2}},                         \label{eq:sub}\\
 \max_{\A\in\mathfrak F_b(e)} c_m(\A)
    &=e\ceil{\frac{(b-2)m}{2}}.                        \label{eq:flag}
\end{align}
For each \(b,e\), a single family in each class attains the
corresponding maximum for every \(m\).
\end{theorem}

Already for \(b=3\), \(e=2\), and \(m=1\), the two formulas differ.
Three subspaces then cost at most one dimension. Three flags with
two steps each can cost two. On taking two copies the maxima
coincide at two. In general the difference is
\(\lfloor e/2\rfloor\) when \(bm\) is odd and zero otherwise.

In both classes the largest possible slope \(\gamma\) is
\((b-2)e/2\), by the simultaneous extremizers. The upper bounds
come from selecting equations on the space of relations in a
shortest list. The lower bounds use a common obstruction supported
on the edges of a complete graph.

\subsection{Intersections and the space of relations}\label{sec:relations}

For a subset \(T\subseteq I\), put
\[
       U_T^+=\sum_{j\notin T} U_{T\cup\{j\}},\qquad
       q_T=\dim(U_T/U_T^+).
\]
In particular \(U_I^+=0\). The term for \(T=\varnothing\)
accounts for any part of the ambient space unused by the family.

\begin{proposition}\label{prop:lift}
One has \(g(\A)=\sum_{T\subseteq I}q_T\) and
\(\eta(\A^{[m]})=m\eta(\A)\). There is a surjection
\(\pi:E\to V\), with \(\dim E=g(\A)\), and a coordinate family
\((C_i)_{i\in I}\) in \(E\) such that
\begin{equation}\label{eq:lift}
       \pi(C_T)=U_T\quad(T\subseteq I),\qquad
       C_T=\bigcap_{i\in T} C_i .
\end{equation}
Its kernel \(R\) has dimension \(\eta(\A)\) and satisfies
\(R\cap C_I=0\).
\end{proposition}

\begin{proof}
A nonzero vector in a generating list has a membership set
\(\{i:v\in U_i\}\). In the quotient \(U_T/U_T^+\) only vectors
of membership set exactly \(T\) can contribute. At least \(q_T\)
such vectors are required.

Choose a complement \(B_T\) of \(U_T^+\) in \(U_T\). Descending
induction under inclusion gives \(U_T=\sum_{J\supseteq T} B_J\).
Take \(E=\bigoplus_{T\subseteq I}B_T\) as an external direct sum,
let \(\pi\) be addition, and set
\(C_i=\bigoplus_{T\ni i}B_T\). Bases of the summands give the
required list and \eqref{eq:lift}. The restriction of \(\pi\) to
\(C_I=B_I\) is injective. Finally, all intersections and sums
in the definition of \(q_T\) commute with taking \(m\) direct
copies. Each \(q_T\) is therefore multiplied by \(m\).
\end{proof}

Fix this presentation. Write \((e_\omega)_{\omega\in\Om}\) for
the coordinate basis of \(E\) and \((x_\omega)_{\omega\in\Om}\)
for its dual basis. Let
\[
 D_i=\{\omega:e_\omega\notin C_i\},\qquad
 \ell_\omega=x_\omega|_R,\qquad
 L_i=\spn\{\ell_\omega:\omega\in D_i\}\subseteq R^* .
\]
Thus \(L_i\) is the annihilator of \(R\cap C_i\) in \(R^*\).
In particular \(\sum_i L_i=R^*\). We keep the labels of the
\(\ell_\omega\), since different coordinates can induce the
same functional.

\begin{lemma}\label{lem:glue}
For any two indices one has
\begin{equation}\label{eq:pair}
       L_i\cap L_j
       =\spn\{\ell_\omega:\omega\in D_i\cap D_j\}.
\end{equation}
For any three indices one has
\begin{equation}\label{eq:distribute}
       L_k\cap(L_i+L_j)=(L_k\cap L_i)+(L_k\cap L_j).
\end{equation}
\end{lemma}

\begin{proof}
If \(y_i+y_j\in R\) with \(y_i\in C_i\), \(y_j\in C_j\), lift
\(\pi y_i=-\pi y_j\) to \(z\in C_i\cap C_j\) by \eqref{eq:lift}.
Subtract \(z\) from \(y_i\) and add it to \(y_j\). This proves
\[
       R\cap(C_i+C_j)=(R\cap C_i)+(R\cap C_j).
\]
Taking annihilators in \(R^*\) proves \eqref{eq:pair}, since the
coordinates omitted by \(C_i+C_j\) are exactly \(D_i\cap D_j\).

We claim that linear functionals on \(L_i,L_j,L_k\) that agree
on pairwise intersections extend to a single functional on \(R^*\).
Represent each by evaluation at some \(r_a\in R\), for
\(a\in\{i,j,k\}\). On each \(D_a\), prescribe the coordinates
of a vector \(x\in E\) to be those of \(r_a\). The prescriptions
agree on overlaps. Then \(x-r_a\in C_a\) for every \(a\).
By \eqref{eq:lift} there is \(z\in C_i\cap C_j\cap C_k\)
with \(\pi z=\pi x\). Evaluation at \(x-z\in R\) is the desired
extension.

If the right side of \eqref{eq:distribute} were a proper subspace
of the left side, a functional on \(L_k\) could vanish on the
former and be nonzero on the latter. Together with zero on
\(L_i,L_j\), this would contradict the extension property.
\end{proof}

We next record how to use equations on \(E\). A form is supported
on \(D\subseteq\Om\) if it is a linear combination of the
\(x_\omega\) for \(\omega\in D\).

\begin{lemma}\label{lem:cut}
Let \(\mathcal P\) be a list of forms on \(E\) such that for each
\(i\) the forms supported on \(D_i\) restrict to a spanning list
of \(L_i\). Set \(K=\bigcap_{p\in\mathcal P}\ker p\).
Then \(\pi|_K\) is injective and
\[
        \pi K\cap U_i=\pi(K\cap C_i)\quad(i\in I).
\]
If \((K\cap C_i)_i\) admits an adapted basis in \(K\), then
\begin{equation}\label{eq:cut}
        c(\A)\le \dim\spn\mathcal P-\eta(\A).
\end{equation}
\end{lemma}

\begin{proof}
Since the \(L_i\) span \(R^*\), we have \(K\cap R=0\). If
\(x\in K\) and \(\pi x\in U_i\), write \(x=y+r\) with
\(y\in C_i\), \(r\in R\). Every selected form supported on
\(D_i\) vanishes on \(x\) and \(y\), hence on \(r\). It follows
that \(L_i\) annihilates \(r\), so \(r\in C_i\). This gives
the intersection identity. The image of the adapted basis is
adapted in \(\pi K\), whose codimension is
\(\dim V-\dim K=\dim\spn\mathcal P-\dim R\).
\end{proof}

Two types of equations will suffice. First, we may set individual
coordinates to zero and also impose one nonzero equation on each
of several disjoint pairs of coordinates. In every such pair
at most one dimension survives. Thus \(K\) splits into lines
and zero spaces over the pairs and remaining singletons.
Each \(C_i\) respects this decomposition, so an adapted basis
exists. Individual zero equations may also occur inside a pair.

Second, for \(\A^{[m]}\) use the presentation
\(\pi\otimes 1_{\F^m}\). We may impose arbitrary equations within
each block \(e_\omega\otimes\F^m\) separately. Every
\(C_i\otimes\F^m\) contains or omits each block in its entirety.
Taking a basis of the surviving subspace of each block suffices.
In this setting the spaces of required functionals are
\(L_i\otimes(\F^m)^*\), and the term subtracted in
\eqref{eq:cut} is \(m\eta(\A)\).

\begin{lemma}\label{lem:sections}
Suppose \(H\le V\) is a restriction with an adapted basis.
There is a linear section \(s:H\to E\) of \(\pi\) over \(H\)
such that \(s(H\cap U_i)\subseteq C_i\) for every \(i\).
For each \(i\), every form in \(L_i\) extends to a form on \(E\)
which vanishes on \(s(H)\) and is supported on \(D_i\).
Any matrix whose rows are such extensions has rank at most
\(\eta(\A)+\codim_V H\).
\end{lemma}

\begin{proof}
Lift each vector of the adapted basis using \eqref{eq:lift} for
the full set of its memberships. Extend linearly to obtain \(s\).
Then \(R\cap(s(H)+C_i)=R\cap C_i\), since
\(s(h)+y\in R\) with \(y\in C_i\) forces \(h\in H\cap U_i\).
An element of \(L_i\) therefore extends by zero on \(s(H)+C_i\)
and then arbitrarily to \(E\). All the rows annihilate \(s(H)\),
which has codimension \(\eta(\A)+\codim_V H\) in \(E\).
\end{proof}

The section argument applies to any presentation satisfying
\eqref{eq:lift}, with \(\dim R\) in place of \(\eta(\A)\).
In particular it applies to every direct power of a shortest
presentation.

\subsection{Selecting equations for flags}\label{sec:flags}

We first prove the upper bound in \eqref{eq:flag}. Its dependence
on the number of chains, regardless of their lengths, follows from
a two-flag construction on \(R^*\).

\begin{lemma}\label{lem:twoflags}
For any two flags in \(\A\) there is a set \(P\subseteq\Om\) of
size at most \(\eta(\A)\) such that
\[
       \spn\{\ell_\omega:\omega\in P\cap D_i\}=L_i
\]
for every member of either flag. The same assertion holds for
one flag.
\end{lemma}

\begin{proof}
In the presentation of Proposition~\ref{prop:lift}, inclusion of
two members implies inclusion of their coordinate spaces. Indeed,
a nonzero vector in \(B_T\) belongs to precisely the members with
indices in \(T\), by the definition of \(U_T^+\). Thus the omitted
sets in each flag are nested.

List the two chains of omitted sets in increasing order as
\(D_a,D'_b\) with respective spans \(L_a,L'_b\). Adjoin the empty
set at the beginning and \(\Om\) at the end of each chain. The
terminal spans are \(R^*\). Write \(M_{ab}=L_a\cap L'_b\).
By \eqref{eq:pair}, \(M_{ab}\) is spanned by the forms labelled
by \(D_a\cap D'_b\), including at the new boundary steps.

In increasing order of \(a+b\), at each positive pair of indices
choose from these forms a basis modulo
\(M_{a-1,b}+M_{a,b-1}\). The chosen forms in the rectangle ending
at \((a,b)\) span \(M_{ab}\) by induction. Their number is
\(\dim M_{ab}\), since
\(M_{a-1,b}\cap M_{a,b-1}=M_{a-1,b-1}\) and the successive
dimension differences telescope. The full rectangle therefore
gives a basis of \(R^*\). The terminal row and column give the
required spanning property. An empty second chain proves the
one-flag case.
\end{proof}

For one copy, group the flags into pairs and at most one singleton.
For each group set the coordinates selected in
Lemma~\ref{lem:twoflags} to zero. The number of equations is at
most \(e\lceil b/2\rceil\), where \(e=\eta(\A)\).
By Lemma~\ref{lem:cut},
\begin{equation}\label{eq:oneflag}
                    c_1(\A)\le e(\ceil{b/2}-1).
\end{equation}

For two copies, put the \(b\) flags in cyclic order. Assign to
each edge of the cycle one of the three forms
\(\alpha,\beta,\alpha+\beta\), where \(\alpha,\beta\) are the
coordinate forms of \(\F^2\). Alternate \(\alpha,\beta\), using
\(\alpha+\beta\) on the last edge when \(b\) is odd. The two
forms incident with every vertex are independent over every field.

For each edge use Lemma~\ref{lem:twoflags} on its two flags.
If the edge carries \(\gamma\), impose the equation
\(x_\omega\otimes\gamma=0\) for each selected \(\omega\).
For a member \(i\) of either flag the equations supported on its
omitted blocks supply \(L_i\otimes\gamma\). The two incident edges
supply the whole of \(L_i\otimes(\F^2)^*\). All equations act
within individual two-dimensional blocks, as required after
Lemma~\ref{lem:cut}. Consequently
\[
                    c_2(\A)\le be-2e.
\]
Using \(\lfloor m/2\rfloor\) pairs of copies and
\eqref{eq:oneflag} for the remaining copy, if any, gives
\[
                    c_m(\A)\le e\ceil{\frac{(b-2)m}{2}} .
\]
This proves the upper bound for flags. For an even number of
subspaces it already gives \eqref{eq:sub}.

\subsection{Three subspaces and the rounding term}\label{sec:triple}

For odd \(b\), pairing \(b-1\) subspaces leaves one unpaired
subspace. We instead set aside three subspaces. The following
selection lemma permits us to treat those three at the cost of
one and a half pairs, rounded up. The freedom to take a linear
combination on a pair is essential to the selection below.
For example, take three copies of the same basis of a plane.
Three choices of individual basis vectors cannot make every two
of them independent. The sum of the two coordinate
vectors supplies the missing third direction.

\begin{lemma}\label{lem:threebases}
Let \(A,B,C\) be three labelled bases of a \(t\)-dimensional
space \(X\). Partition \(C\) into \(u=\lfloor t/2\rfloor\)
pairs and \(o=t-2u\) singletons. There are sublists
\(A'\subseteq A\), \(B'\subseteq B\) and a list \(C'\)
consisting of the singletons and one nonzero linear combination
from each pair such that
\begin{enumerate}
\item \(A'\cup B'\) is a basis of \(X\),
\item \(A'\cup C'\) and \(B'\cup C'\) each span \(X\).
\end{enumerate}
In total the three lists have \(\lceil 3t/2\rceil\) entries.
\end{lemma}

\begin{proof}
Use the coordinates given by \(C\). Over a rational function
field \(K\) over \(\F\), let \(\phi:X\otimes K\to K^u\)
read one generic linear form on each pair, with all \(2u\)
coefficients algebraically independent. It ignores the
singletons. For every \(\F\)-subspace \(W\) of \(X\),
\begin{equation}\label{eq:generic}
       \dim_K\phi(W\otimes K)\ge(\dim W-o)/2 .
\end{equation}
Indeed, the coordinate forms in the pairs have rank at least
\(\dim W-o\) on \(W\). Among a maximal independent sublist, at
least half as many distinct pairs occur. One can specialize the
form on each such pair to a selected coordinate, proving the
claimed generic rank.

Use two linear matroids on the disjoint union of the labels of
\(A\) and \(B\). The first uses the original vectors in \(X\).
The second uses the images under \(\phi\), in separate copies of
\(K^u\) for \(A\) and \(B\). Write their rank functions as
\(r_1,r_2\). If \(P\) contains \(a\) labels of \(A\) and \(b'\)
of \(B\), then \eqref{eq:generic} gives
\[
   r_1(P)+r_2(P^{\mathrm c})
    \ \ge\ \max(a,b')+\frac{t-a-o}{2}+\frac{t-b'-o}{2}
    \ \ge\ 2u .
\]
Edmonds' matroid intersection theorem
\cite[Theorem 41.1]{Schrijver} gives \(2u\) labels independent
in both matroids. Exactly \(u\) come from each basis. Extend the
selected vectors to a basis of \(X\) using the remaining labels
of \(A\) and \(B\). This gives \(A'\) and \(B'\).

It remains to choose the forms on the pairs over the original
field. The two determinants from the selected \(u\) images in
each copy of \(K^u\) are nonzero polynomials. Each is homogeneous
linear in the two variables of any one pair when the other pairs
are left as indeterminates. Specialize one pair at a time. For
either determinant the choices that make the remaining polynomial
identically zero form a proper linear subspace of \(\F^2\).
Two proper subspaces cannot cover \(\F^2\), even when
\(\F=\mathbb F_2\). We can therefore preserve both determinants
at every step.

After specialization, \(\ker\phi\) has a basis consisting of
the singleton vectors and one vector in each pair plane. Take
this basis as \(C'\). The selected parts of \(A\) and \(B\)
each map onto \(\F^u\), proving the two spanning conditions.
For \(u=0\) the same argument uses empty determinants equal to one.
\end{proof}

\begin{proposition}\label{prop:three}
Three members \(U_1,U_2,U_3\) of the family can be served in
Lemma~\ref{lem:cut} by at most
\[
      \dim(L_1+L_2+L_3)
         +\ceil{\frac{\dim(L_1\cap L_2\cap L_3)}2}
\]
equations. Apart from individual coordinate equations, only one
equation on each of a number of disjoint coordinate pairs is used.
\end{proposition}

\begin{proof}
Write \(X=L_1\cap L_2\cap L_3\), \(t=\dim X\), and
\(s=\dim(L_1+L_2+L_3)\). For each pair \(i,j\), use
\eqref{eq:pair} to select from \(D_i\cap D_j\) a basis of
\(L_i\cap L_j\) modulo \(X\). Denote its span by \(P_{ij}\).
For each \(i\), select further forms from \(D_i\) spanning a
complement \(P_i\) in \(L_i\) to the sum of its two pairwise
intersections. These choices give a direct sum
\[
 L_1+L_2+L_3
    =X\oplus P_{12}\oplus P_{13}\oplus P_{23}
       \oplus P_1\oplus P_2\oplus P_3 .
\]
To see this, first add \(L_1\) and \(L_2\) along
\(X\oplus P_{12}\). By \eqref{eq:distribute}, the intersection
of \(L_3\) with that sum is exactly
\(X\oplus P_{13}\oplus P_{23}\).
We impose the \(s-t\) selected coordinate equations.

For each pair \(i,j\), project the forms labelled by
\(D_i\cap D_j\) from \(X\oplus P_{ij}\) onto \(X\).
Choose a basis from each projected list. Call these bases
\(A,B,C\) for the pairs \(12,13,23\), respectively. Apply
Lemma~\ref{lem:threebases}. Impose the corresponding equations
on the original coordinates, using the same coefficients before
projection. The components in \(P_{ij}\) are already supplied
by equations supported on \(D_i\cap D_j\). At member \(1\) the
additional forms therefore supply \(X\) by \(A'\cup B'\), at
member \(2\) by \(A'\cup C'\), and at member \(3\) by
\(B'\cup C'\).

Only the basis \(C\) supplies two-coordinate equations. Its
labels are distinct, so those pairs are disjoint. Other single
equations may share their coordinates. The total number is at
most \(s-t+\lceil3t/2\rceil=s+\lceil t/2\rceil\).
\end{proof}

\begin{proof}[Proof of the upper bound in \eqref{eq:sub}]
For one copy and odd \(b\), apply Proposition~\ref{prop:three}
to three members and Lemma~\ref{lem:twoflags} to the remaining
pairs. The former requires at most \(\lceil3e/2\rceil\) equations,
the latter at most \((b-3)e/2\). Their combined supports have
the form allowed after Lemma~\ref{lem:cut}. Hence
\[
             c_1(\A)\le\ceil{be/2}-e=\ceil{(b-2)e/2}.
\]
For even \(b\) this follows from Section~\ref{sec:flags}.
Apply the one-copy bound to \(\A^{[m]}\), whose defect is \(me\)
by Proposition~\ref{prop:lift}.
\end{proof}

\subsection{Extremal families on a complete graph}\label{sec:graph}

Let \(e>0\). Write \(\mathcal E\) for the edge set of the complete
graph on \([b]=\{1,\ldots,b\}\). Set
\[
 E=\bigoplus_{a\in\mathcal E}\F^e,\qquad
 R=\{(z)_{a\in\mathcal E}:z\in\F^e\},\qquad
 V=E/R .
\]
Write \(\pi:E\to V\) for the quotient. For a vertex \(i\) and
\(1\le h\le e\) let
\[
 C_{i,h}=\{x\in E:x_{a,j}=0\ \text{if } i\in a,\ 1\le j\le h\},
 \qquad U_{i,h}=\pi C_{i,h}.
\]
We consider the \(b\) subspaces \(U_{i,e}\) and the \(b\) flags
\(U_{i,1}\supseteq\cdots\supseteq U_{i,e}\).

\begin{lemma}\label{lem:graphdefect}
For both families the displayed presentation preserves all
intersections and is shortest. Their defects are \(e\).
\end{lemma}

\begin{proof}
A class \(\pi x\) belongs to \(U_{i,h}\) if and only if the first
\(h\) entries of \(x_a\) are constant over the edges \(a\)
incident with \(i\). For any simultaneous memberships, the
prescribed constants agree wherever their levels overlap. For
two distinct vertices this follows by looking at the edge joining
them. Subtract one diagonal vector with the prescribed entries,
using zero for unspecified entries. This gives a representative
in the intersection of the corresponding coordinate spaces.

For an edge \(a=\{i,j\}\), intersect \(U_{k,e}\) over all
\(k\notin a\). The resulting space is exactly the image of the
\(a\)-summand. The quotient is injective on that summand. Images
of different summands have zero pairwise intersection, since there
are at least three edges. Any list generating all intersections
must therefore contain \(e\) independent entries for each
edge, with no entry counted for two different edges.
The coordinate list has this length and works for both families.
Subtracting \(\dim V\) gives the assertion.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:main}]
We use a rank count. Suppose the rows of a matrix
are grouped by \(b\) vertices and the columns by edges. Each
column is supported on the two endpoint groups of its edge.
If the rows at each vertex have rank \(r\), any column basis
contains at least \(r\) columns nonzero at that vertex. Counting
the incidences of the basis columns gives
\begin{equation}\label{eq:edgecount}
                         \rank M\ge\ceil{br/2}.
\end{equation}

Take \(m\) copies. Identify \(R\otimes\F^m\) with \(e\) successive
levels of dimension \(m\), repeated on every edge. Let \(H\)
be an arbitrary restriction with an adapted basis and put
\(c'=\codim H\). Lemma~\ref{lem:sections} supplies rows vanishing
on the same section of \(H\). Their combined rank is at most
\(me+c'\).

For the subspaces \(U_{i,e}\), choose at each vertex rows
extending all \(me\) coordinate forms of the diagonal space.
They are supported on the incident edges and have rank \(me\)
there. Hence \(me+c'\ge\lceil bme/2\rceil\) by
\eqref{eq:edgecount}. This gives \eqref{eq:sub}.

For the flags, at each vertex \(i\) and level \(h\), use the
member \(U_{i,h}\) to extend just the \(m\) coordinate forms
of level \(h\) on the diagonal. They belong to the corresponding
space of required forms, since they vanish on the diagonal
vectors whose first \(h\) levels are zero. The extensions use
only the incident edges at levels at most \(h\). Order the row
and column groups by level. The resulting matrix is block lower
triangular. In the diagonal block at level \(h\), the rows at
each vertex still have rank \(m\), as is seen by evaluation
on diagonal vectors supported at that level. Thus each diagonal
block has rank at least \(\lceil bm/2\rceil\). Selecting a
nonsingular minor of this size in each diagonal block gives a
nonsingular block triangular minor of the whole matrix. It follows
that
\[
              me+c'\ge e\ceil{bm/2}.
\]
This is the lower bound in \eqref{eq:flag}. The families used
above are independent of \(m\). If \(e=0\), any coordinate
family gives equality in the corresponding statement.
\end{proof}

\begin{example}\label{ex:plane}
For \(b=3\) and \(e=2\), the ambient space is the quotient of
three copies of \(\F^2\) by their common diagonal. The three members
\(U_{i,2}\) are planes in a four-dimensional space. Each flag
adds a hyperplane \(U_{i,1}\) containing its plane. With only
the planes, the six required rows have rank at least three.
With both steps present, two diagonal blocks each require rank
at least two. The kernel dimension is two in both presentations.
This accounts for the change in restriction cost from one to two.
\end{example}

\section{A single relation and linear information dispersal}\label{sec:one}

Suppose \(\eta(\A)=1\) and let \(w\) generate \(R\) in a shortest
presentation as in Section~\ref{sec:relations}. Write
\(S=\{\omega:x_\omega(w)\ne0\}\), and set
\[
        \HH=\{D_i\cap S:i\in I,\ D_i\cap S\ne\varnothing\}.
\]
We view \(\HH\) as a hypergraph on \(S\). It is nonempty because
the \(L_i\) span \(R^*\). Each nonzero \(L_i\) equals \(R^*\).
Consequently \eqref{eq:pair} makes the edges of \(\HH\) pairwise
intersecting. We rescale the basis on \(S\) so that the nonzero
coordinates of \(w\) are one.

A transversal meets every edge. Write \(s_m(\HH)\) for the
minimum sum of dimensions in the spanning problem on the right
of \eqref{eq:span}, and let
\[
 \tau_m=\min\left\{\sum_{\omega\in S}a_\omega:
   a_\omega\in\mathbb Z_{\ge0},\
   \sum_{\omega\in D}a_\omega\ge m\quad(D\in\HH)\right\}.
\]
One may truncate every entry
to \(m\). Allowing real nonnegative entries when \(m=1\)
gives \(\tau^*\), and \(\tau_1=\tau\).

\begin{proposition}\label{lem:cover}
For every positive integer \(m\) one has \(c_m(\A)+m=s_m(\HH)\).
In full, the formula is
\begin{equation}\label{eq:span}
 c_m(\A)+m
  =\min\left\{\sum_{\omega\in S}\dim P_\omega:
       P_\omega\le(\F^m)^*,\
       \sum_{\omega\in D}P_\omega=(\F^m)^*\ (D\in\HH)\right\}.
\end{equation}
In particular \(c_m(\A)\ge\tau_m-m\).
\end{proposition}

\begin{proof}
For the upper bound in \eqref{eq:span}, impose
\(x_\omega\otimes p=0\) for a basis of each \(P_\omega\).
Since \(x_\omega(w)=1\) on \(S\), these equations supply all
the required forms at each nonzero \(L_i\). They act separately
within coordinate blocks, so Lemma~\ref{lem:cut} applies.

For the reverse inequality take a minimizing restriction \(H\).
For each edge \(D\) choose a member \(i\) with \(D_i\cap S=D\).
Use Lemma~\ref{lem:sections} to extend the same \(m\) coordinate
forms on \(w\otimes\F^m\) using this member. Stack the resulting
row blocks and discard columns outside \(S\), giving a matrix
\(M\) with \(\rank M\le m+c_m(\A)\). Its block \(M_D\) is
supported on the columns indexed by \(D\). If
\(J:\F^m\to\bigoplus_{\omega\in S}\F^m\) is the diagonal
inclusion, then \(M_DJ=I_m\) for every edge.

Choose a column basis \(N\) of \(M\), keeping the label of
each chosen column, and factor \(M=NB\). Put \(Y=BJ\).
For each \(\omega\), let \(P_\omega\) be the span of the rows
of \(Y\) indexed by basis columns with label \(\omega\).
In the equation
\[
                              N_DY=I_m
\]
the row block \(N_D\) of \(N\) uses only columns with labels in
\(D\). The rows of \(Y\) with these labels must therefore span
\((\F^m)^*\). Moreover \(\sum_\omega\dim P_\omega\) is at most
the number of rows of \(Y\), namely \(\rank M\). This proves
\eqref{eq:span}. Taking dimensions on each edge gives the integer
covering bound.
\end{proof}

The factorization shows that an optimum can always be obtained
by equations acting within individual coordinate blocks. In
the language of linear multicast, a vertex transmits the
evaluations of a basis of \(P_\omega\) on a message in \(\F^m\).
A receiver seeing the vertices in \(D\) recovers the message
precisely when the sum in \eqref{eq:span} is the whole dual.
For the related combination networks see Etzion and
Wachter-Zeh \cite{EW}.

\begin{proposition}\label{prop:converse}
Every finite pairwise intersecting hypergraph with nonempty
edges and \(\tau\ge2\) occurs in the construction above.
\end{proposition}

\begin{proof}
For a hypergraph on \(S\), take \(V=\F^S/\F{\bf 1}\), where
\({\bf 1}\) denotes the all-ones vector, and let \(U_D\) be the
image of \(\F^{S\setminus D}\) for each edge \(D\).
Membership in \(U_D\) means that the coordinates of a representative
are constant on \(D\). For simultaneous memberships these constants
agree by pairwise intersection. Thus the quotient preserves all
intersections, and \(\eta\le1\). If an adapted basis existed,
Lemma~\ref{lem:sections}, applied to this presentation, would give
a matrix of rank at most one with a row for each edge, supported
there and taking value one on \({\bf 1}\). Any nonzero column
would meet every edge, contrary to \(\tau\ge2\). Thus the defect
is one, and the presentation is shortest. Its omitted sets recover
the given edges.
\end{proof}

\subsection{The least period}

For the next statement let \(\HH\) be any nonempty finite
hypergraph without empty edges. There is no intersection hypothesis.

\begin{theorem}\label{thm:sequence}
The sequence \(s_m(\HH)-m\tau^*(\HH)\) is eventually periodic
with least eventual period
\[
             \gcd\{h\ge1:\tau_h(\HH)=h\tau^*(\HH)\}.
\]
Its eventual values are computable by a finite calculation.
If a minimum fractional transversal is strictly positive on
every vertex, then \(s_m(\HH)=\tau_m(\HH)\) for all sufficiently
large \(m\).
\end{theorem}

\begin{proof}
Delete isolated vertices. Take a single row type \(\F^\HH\)
and a column type \(\F^{\{D\in\HH:\omega\in D\}}\) for each
vertex \(\omega\). Allow scalar multiples of the coordinate
inclusion from each column type. With \(m\) row copies a single
copy of a column type supplies one vector in \(\F^m\), repeated
at all edges incident with the vertex. Regrouping by edges shows
that full row rank is precisely the spanning requirement. The
minimum total number of column copies is \(s_m\), since redundant
vectors may be discarded at a vertex.

As in Section~\ref{sec:adapt}, the full row rank condition gives
a face of the rank monoid, and the pairs of message length and
total number of columns form a finitely generated monoid.
Discard generators of length zero, which cannot reduce cost.
There is a feasible choice of length one. To apply the shortest
path proof of Theorem~\ref{thm:adapt} it remains to identify
the slope and the gcd of the optimal lengths.

Clearly \(s_m\ge\tau_m\ge m\tau^*\).
If \(\tau_h=h\tau^*\), take an optimal integer cover
\((a_\omega)\) at \(h\). Over any field with at least \(|S|\)
elements, choose distinct \(t_\omega\). Identify the message
space with the polynomials of degree less than \(h\).
Let \(P_\omega\) annihilate all multiples of
\((X-t_\omega)^{a_\omega}\) in this space, taking the full
annihilator. This costs at most \(a_\omega\) dimensions.
A polynomial killed by all the spaces on an edge would be
divisible by a product of degree at least \(h\), hence zero.
Over a smaller field apply the construction over extensions
of every sufficiently large degree \(n\) and restrict scalars
to obtain \(s_{nh}=nh\tau^*\). Over a large field use direct
sums. Rationality of the covering polytope with weights bounded
by one supplies at least one such \(h\). This proves the slope
and gcd assertions exactly as in Theorem~\ref{thm:adapt}.

For the last assertion choose a strictly positive rational
optimum, by averaging rational vertices on its optimal face
if necessary. Clear denominators to get a positive integral
optimal \(h\)-cover of weight \(h\tau^*\). In each residue
modulo \(h\), \(\tau_m-m\tau^*\) is nonincreasing and discrete,
so eventually constant. Adding the fixed positive cover after
this point gives optimal covers with every weight tending to
infinity. In the polynomial construction use pairwise coprime
polynomials of the indicated degrees in place of the powers of
linear factors. Over \(\mathbb F_q\), the number of monic
irreducibles of degree \(a\) tends to infinity, since at most
\(\sum_{i\le a/2}q^i\) elements of \(\mathbb F_{q^a}\) belong
to proper subfields and each remaining minimal polynomial has
\(a\) roots. Thus the construction works for all large \(m\).
\end{proof}

For a family of defect one, \eqref{eq:span} now gives
\(c_1=\tau-1\) and \(\gamma=\tau^*-1\). The lowest order
term can depend on more than the denominator of \(\gamma\).

\begin{example}[An integral slope and period three]\label{ex:period3}
On \(\mathbb Z/5\mathbb Z\) and an extra point \(\infty\),
take the ten triples
\[
      \{\infty,i,i+1\},\qquad \{i,i+1,i+3\}
                 \quad(i\in\mathbb Z/5\mathbb Z).
\]
Every point belongs to five triples and every pair to two.
Consequently each triple meets every other triple. Indeed, its
three points have twelve incidences with the other nine triples,
and exactly three of these triples meet it in two points.
The \(10\)-by-\(6\) incidence matrix \(M\) satisfies
\(M^{\mathsf T}M=3I+2{\bf 1}{\bf 1}^{\mathsf T}\) over the reals.
Averaging the constraints gives \(\tau^*=2\), attained by the
constant weight \(1/3\). Every optimum makes every constraint
tight, so the rank of \(M\) makes this optimum unique. Thus
\(\{h\ge1:\tau_h=2h\}=3\mathbb Z_{>0}\).

In fact \(s_m=2m+\mathbf1_{3\nmid m}\) for every \(m\) and
every field. The lower bound follows from uniqueness and
integrality. For \(m=1\) use a triple as a transversal.
For \(m=2\), assign to the five cyclic points the lines
\(A,B,A,B,C\) for three distinct lines of a plane, and assign
zero to \(\infty\). For \(m=3\), the lines in order \(0,1,2,3,4,\infty\)
are generated by the columns of
\[
             \begin{pmatrix}
              1&0&1&1&0&0\\
              0&1&1&0&1&0\\
              0&0&0&1&1&1
             \end{pmatrix}.
\]
The determinants for the ten displayed triples are all \(1\)
or \(-1\). Direct sums give the formula for every \(m\).
By Proposition~\ref{prop:converse} this yields a five-dimensional
family with \(\gamma=1\) and \(c_m=m+\mathbf1_{3\nmid m}\).
\end{example}

\subsection{A field dependence that persists}\label{sec:field}

\begin{theorem}\label{thm:persist}
The same coordinate construction over every field gives a family
of \(210\) subspaces in dimension ten with defect one and limiting
cost \(3/4\). For every \(t\ge3\) this family satisfies
\[
  \big(c_{4t},c_{4t+1},c_{4t+2},c_{4t+3}\big)
       =3t(1,1,1,1)+(0,2,2+\epsilon_\F,3),
\]
where \(\epsilon_\F=1\) if \(|\F|=2\) and zero otherwise.
\end{theorem}

\begin{proof}
Take disjoint sets \(X,Y\) of sizes seven and four. The edges
are all unions of four points of \(X\) and two points of \(Y\).
They intersect in \(X\) and have no common point.
Proposition~\ref{prop:converse} gives the claimed presentation,
with \(\binom74\binom42=210\) members. Assigning \(1/4\) to
each point of \(X\) and zero to \(Y\) gives a fractional cover.
Averaging the edge inequalities yields
\(\frac47 w(X)+\frac12 w(Y)\ge1\), where \(w\) denotes total
weight. Thus \(\tau^*=7/4\).

Let \(m=4t+r\), with \(0\le r\le3\). For any integer cover
write \(x\) for the sum of its four smallest entries in \(X\),
and \(y\) for the sum of its two smallest entries in \(Y\).
Then \(x+y\ge m\). The total weight is at least
\[
           x+y+3\ceil{x/4}+2\ceil{y/2}.
\]
The minimum of this expression occurs at \(x+y=m\), since it
strictly increases in each variable. Relative to \(m+3t\),
the excess on this line is
\(3\lceil(r-y)/4\rceil+2\lceil y/2\rceil\).
Increasing \(y\) by four increases the excess by one.
For \(0\le y\le3\) the values are
\[
 \begin{array}{c|rrrr}
 r\backslash y&0&1&2&3\\ \hline
 0&0&2&2&4\\
 1&3&2&2&4\\
 2&3&5&2&4\\
 3&3&5&5&4
 \end{array}
\]
For \(r=2\) the unique minimum occurs at \(y=2\).
Equality in the weight bound then forces every entry in \(X\)
to be \(t\) and every entry in \(Y\) to be one.

Suppose \(r=2\). If \(c_m=3t+2\), the minimizing spaces in \eqref{eq:span}
must have precisely these dimensions. Quotient the common
\(m\)-space by the sum of any four spaces from \(X\). The
quotient has dimension at least two, and any two of the four
lines from \(Y\) must span it. This requires four distinct
lines in a plane, impossible over \(\mathbb F_2\).

For the matching upper bounds when \(r\le2\), split the
common dual space into summands of dimensions \(4t\) and \(r\).
In the first, assign to \(X\) seven \(t\)-spaces of which any
four span. Over an extension of degree \(t\) of a finite field,
use the seven lines generated by \((1,z,z^2,z^3)\) at distinct
parameters, possible since \(2^t\ge7\), and restrict scalars.
Over an infinite field take \(t\) direct copies. The Vandermonde
determinant proves the spanning assertion.
For \(r=0\) assign zero to \(Y\). For \(r=1\) assign the second
summand to three points of \(Y\) and zero to the fourth. For
\(r=2\) assign four distinct lines if possible. Over \(\mathbb F_2\)
use its three lines and the whole plane. In each case every
pair in \(Y\) supplies the second summand. Finally, for \(r=3\)
apply the same construction with \(t+1\), then quotient the
\(4t+4\) dimensional space by a line in one of the seven spaces.
The total dimension is at most \(7(t+1)-1\) and any four
images span. Set all spaces on \(Y\) to zero. Substitution in
\eqref{eq:span} gives the stated costs.
\end{proof}

\section{Questions}
Theorem~\ref{thm:lower} gives a determining radius at least
\(r^{p-2}\) for \(p=2h+2\) types of dimensions at most
\(r+3\). Can the exponent in the upper bound be made linear in
\(p\) over every field? The loss in Section~\ref{sec:monoid}
comes from applying the compression bound at successive
dimensions of the span of small slacks. A second question is
to find intrinsic conditions on a subspace arrangement for
which all the remainder values in \eqref{eq:adapt-period}
are unchanged by field extension.

\subsection*{AI use declaration}
OpenAI Codex generated the working drafts of the statements,
proofs, examples and exposition, developed the mathematical
arguments, searched for references and wrote and ran the
finite checks. Its use included the compression argument, the
rank bounds and the applications to subspaces and information
dispersal. The proofs do not depend on the computer calculations.


\begin{thebibliography}{99}

\bibitem{AJ}
V.~Arvind and P.~S.~Joglekar,
\emph{On efficient noncommutative polynomial factorization via
Higman linearization},
\href{https://arxiv.org/abs/2202.09883}{arXiv:2202.09883}.

\bibitem{BC}
P.~B\'eguin and A.~Cresti,
\emph{General information dispersal algorithms},
Theoret. Comput. Sci. \textbf{209} (1998), 87--105.
\doi{10.1016/S0304-3975(97)00098-4}.

\bibitem{Chindris}
C.~Chindri\c{s},
\emph{Orbit semigroups and the representation type of quivers},
\href{https://arxiv.org/abs/0708.3413}{arXiv:0708.3413}.

\bibitem{CK}
C.~Chindri\c{s} and D.~Kline,
\emph{Edmonds' problem and the membership problem for orbit
semigroups of quiver representations},
\href{https://arxiv.org/abs/2008.13648}{arXiv:2008.13648}.

\bibitem{DMdegree}
H.~Derksen and V.~Makam,
\emph{Polynomial degree bounds for matrix semi-invariants},
\href{https://arxiv.org/abs/1512.03393}{arXiv:1512.03393}.

\bibitem{DMquiver}
H.~Derksen and V.~Makam,
\emph{Degree bounds for semi-invariant rings of quivers},
\href{https://arxiv.org/abs/1603.00417}{arXiv:1603.00417}.

\bibitem{DMsmall}
H.~Derksen and V.~Makam,
\emph{The regularity lemma is false over small fields},
Comm. Algebra \textbf{48} (2020), 1333--1339.
\doi{10.1080/00927872.2019.1684507}.

\bibitem{DJS}
S.~Di Rocco, K.~Jabbusch and G.~G.~Smith,
\emph{Toric vector bundles and parliaments of polytopes},
Trans. Amer. Math. Soc. \textbf{370} (2018), 7715--7741.
\doi{10.1090/tran/7201}.

\bibitem{EW}
T.~Etzion and A.~Wachter-Zeh,
\emph{Vector network coding based on subspace codes outperforms
scalar linear network coding},
IEEE Trans. Inform. Theory \textbf{64} (2018), 2460--2473.
\doi{10.1109/TIT.2018.2797183}.

\bibitem{IQS}
G.~Ivanyos, Y.~Qiao and K.~V.~Subrahmanyam,
\emph{Non-commutative Edmonds' problem and matrix semi-invariants},
\href{https://arxiv.org/abs/1508.00690}{arXiv:1508.00690}.

\bibitem{IQS2}
G.~Ivanyos, Y.~Qiao and K.~V.~Subrahmanyam,
\emph{Constructive noncommutative rank computation is in
deterministic polynomial time},
\href{https://arxiv.org/abs/1512.03531}{arXiv:1512.03531}.

\bibitem{Iwamasa}
Y.~Iwamasa,
\emph{Blow-up size for the noncommutative rank of linear
symbolic matrices with low-rank coefficients},
\href{https://arxiv.org/abs/2611.31963v2}{arXiv:2611.31963v2}.

\bibitem{JK}
A.~Jafari and K.~Kaveh,
\emph{Helly theorems for lattice of flats of a matroid},
preprint, 2026.
\href{https://arxiv.org/abs/2610.36566}{arXiv:2610.36566}.

\bibitem{Klyachko}
A.~A.~Klyachko,
\emph{Equivariant bundles on toral varieties},
Math. USSR-Izv. \textbf{35} (1990), 337--375.
\href{https://doi.org/10.1070/IM1990v035n02ABEH000707}{\texttt{10.1070/}\allowbreak\texttt{IM1990v035n02ABEH000707}}.

\bibitem{MR}
F.~Maturana and K.~V.~Rashmi,
\emph{Irregular array codes with arbitrary access sets for
geo-distributed storage}, Proc. IEEE Int. Symp. Inform. Theory,
2021, 3002--3007. \doi{10.1109/ISIT45174.2021.9517809}.

\bibitem{NR}
M.~Naor and R.~M.~Roth,
\emph{Optimal file sharing in distributed networks},
SIAM J. Comput. \textbf{24} (1995), 158--183.
\doi{10.1137/S0097539792237462}.

\bibitem{Rado}
R.~Rado, \emph{A theorem on independence relations},
Quarterly Journal of Mathematics, Oxford Series \textbf{13} (1942), 83--89.
\doi{10.1093/qmath/os-13.1.83}.

\bibitem{Schrijver}
A.~Schrijver, \emph{Combinatorial Optimization. Polyhedra and
Efficiency}, Algorithms and Combinatorics, vol.~24,
Springer-Verlag, Berlin, 2003.

\end{thebibliography}
\end{document}